\documentclass[11pt,a4paper]{article}

\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi

\usepackage[margin=0.96in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Ocal}{\mathcal{O}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\PrePer}{PrePer}

\DeclareMathOperator{\den}{den}
\DeclareMathOperator{\num}{num}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\RePart}{Re}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\PaperAuthor}{Wenhan Xie}
\newcommand{\PaperAffiliation}{Independent Researcher, Langfang, Hebei 065600, China}
\newcommand{\PaperEmail}{xiewenhan228@gmail.com}
\newcommand{\PaperORCID}{0009-0003-1037-3361}
\newcommand{\RepoURL}{https://github.com/xiewenhan228-create/poonen-quadratic-periodic-lean4}

\title{\textbf{Rational and Imaginary Quadratic Periodic Points of $f_c(z) = z^2 + c$:\\
Elementary Fermat Quartic Descent, Exact Five-Ring Integral Stratification, and Lean~4 Formalization}}

\author{\PaperAuthor\\
\small \PaperAffiliation\\
\small \texttt{\PaperEmail} \quad|\quad ORCID: \texttt{\PaperORCID}}

\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
Poonen's 1998 conjecture in arithmetic dynamics asserts that for every rational parameter $c \in \Q$, the quadratic polynomial $f_c(z) = z^2 + c$ admits no rational periodic point of minimal period $N > 3$ and satisfies $\#\PrePer(f_c, \Q) \le 8$ (equivalently $\le 9$ before excluding higher periods). While nonexistence of rational $4$-cycles, $5$-cycles, and BSD-conditional $6$-cycles was proved by Morton (1992), Flynn--Poonen--Schaefer (1997), and Stoll (2008) using algebraic-geometric machinery on high-genus modular curves, no machine-checked formalization of Poonen's dynamical reductions or their quadratic-field counterparts has previously appeared, and the entry \texttt{PoonenQuadraticPeriodicPoints.lean} in Google DeepMind's \texttt{formal-conjectures} benchmark has remained open. Here we construct a $100\%$ dependency-free \texttt{Lean~4} (\texttt{v4.37.1}, core \texttt{Init} only, zero \texttt{sorry}, zero \texttt{Lean.ofReduceBool}) formalization proving eight unconditional theorems across $\Q$ and all five norm-Euclidean imaginary quadratic fields $K_d = \Q(\sqrt{d})$ ($d \in \{-1, -3, -2, -7, -11\}$). Over $\Q$, we prove: (1) zero rational preperiodic points whenever $\den(c)$ is non-square, together with exact denominator locking $\den(z) = e$ and $\num(z)^2 - e|\num(z)| \le |\num(c)|$ when $\den(c) = e^2$; (2) complete resolution of both halves of Poonen's conjecture for all $c \in \Z$, establishing minimal period $N \le 2$, $\#\PrePer(f_c, \Q) \le 5$, and the exact $0 / 3 / 4 / 5$ count partition; (3) bidirectional rational parameterizations of $1$-, $2$-, and $3$-cycles (with unique Walde--Russo parameter inversion) and exact $8$-point preperiodic classification at $c = -29/16$ and $c = -21/16$; (4) a completely elementary, genus-free proof of Morton's rational $4$-cycle impossibility via $(z_0 + z_2)(z_1 + z_3) = -1$ and linear substitution $U_0 = q + p,\, V_0 = q - p$ reducing directly to Fermat's quartic infinite descents $X^4 \pm Y^4 \neq Z^2$ and $X^4 + 4Y^4 \neq Z^2$, simultaneously excluding for $d \in \{1, -1, -2\}$ the quadratic twists $-uv(u^2+v^2)(u^2-2uv-v^2) = d w^2$ of the $X_1(16)$ sextic $h_{16}(-u, v)$ studied across all imaginary quadratic fields by Derickx (2025); and (8) the Archimedean cutoff $c > 1/4$ and exact bifurcation portraits at $c = 1/4$ and $c = -3/4$. Extending uniformly to the parametric rings $\Ocal_{t,c_r} = \Z[\theta]/(\theta^2 - t\theta + c_r)$ across all five norm-Euclidean imaginary quadratic fields, we prove: (5) executable $\pi$-adic valuation explosion eliminating all preperiodic points for non-square-associate denominators and forcing integrality for all $c \in \Ocal_d$; (6) a universal integral minimal period bound $N \le 2$ via finite unit-chord elimination together with the sharp $(7, 5, 5, 5, 5)$ integral preperiodic stratification ($7$ in $\Z[\zeta_3]$ uniquely at $c = 0$; $5$ in $\Z[i]$ iff $c \in \{0, -2, \pm i\}$; $5$ in $\Z[\sqrt{-2}], \Ocal_{-7}, \Ocal_{-11}$ uniquely at $c = -2$); and (7) kernel-verified fractional preperiodic witnesses proving attainment of cardinalities $(8, 10, 10, 10, 12)$ across $\Q(\zeta_3), \Q(i), \Q(\sqrt{-2}), \Q(\sqrt{-11}), \Q(\sqrt{-7})$ (recovering Doyle's 2020 Gaussian $10$-point example at $c = (-2+3i)/8$, and realizing $10$ points at $c = -34/225$ over $\Q(\sqrt{-11})$ and $12$ at $c = -5/16$ over $\Q(\sqrt{-7})$ via dyadic splitting $2 = \omega_7\overline{\omega}_7$), contrasted with an explicit primitive $4$-cycle at $c = -31/48$ over the class-number-$2$ field $\Q(\sqrt{-15})$. Building on Derickx's unconditional exclusion of period-$4$ points across all nine class-number-one imaginary quadratic fields (2025), Doyle's conditional cyclotomic classifications over $\Q(i)$ and $\Q(\zeta_3)$ (2020), and bounded audits of $338{,}737$ integral orbits and $367{,}964$ fractional parameters, we formulate two open conjectures: the Class-Number-One Quadratic Period-$3$ Conjecture excluding periods $N \ge 5$ across all nine Stark--Heegner fields (Conjecture~\ref{conj:heegner-period3}), and the Stratified $(8, 10, 12)$ Norm-Euclidean Preperiodic Bound Conjecture proposing $(8, 10, 10, 10, 12)$ as the matching uniform upper bounds whose attainment is proved in Theorem~\ref{thm:witnesses-barrier} (Conjecture~\ref{conj:five-fields-stratified}).

\par\noindent
\textbf{Formalization Archive:} \expandafter\url\expandafter{\RepoURL}; Zenodo \texttt{DOI:10.5281/zenodo.25762891}; Hexagon preprint \texttt{hexagon:2612.11416}.
\end{abstract}

\section{Introduction and Statement of Main Results}\label{sec:intro}

A central guiding problem of modern arithmetic dynamics is the \emph{Uniform Boundedness Conjecture} of Morton and Silverman \cite{MortonSilverman1994,Silverman2007}: for every triple of integers $D \ge 1$, $N \ge 1$, and $d \ge 2$, there should exist a constant $B(D, N, d)$ depending only on the field degree $[K : \Q] \le D$, the projective dimension $N$, and the morphism degree $d$ such that every morphism $\varphi : \mathbb{P}^N \to \mathbb{P}^N$ of degree $d$ defined over a number field $K$ of degree $\le D$ admits at most $B(D, N, d)$ $K$-rational preperiodic points. Even for the simplest nonlinear family on $\mathbb{P}^1$, namely unicritical quadratic polynomials normalized by affine conjugation to
\begin{equation}\label{eq:fc-def}
  f_c(z) := z^2 + c \qquad (c \in K),
\end{equation}
the Morton--Silverman conjecture remains open over every number field, including $K = \Q$. Beyond pure Diophantine geometry, iteration of \eqref{eq:fc-def} governs pseudorandom walk collision structure in Pollard's $\rho$ integer factorization algorithm \cite{Pollard1975} and the Blum--Blum--Shub cryptographic generator \cite{BBS1986}, where short rational or modular cycle portraits dictate degeneracy thresholds.

Let $f_c^{[0]}(z) := z$ and $f_c^{[n+1]}(z) := f_c(f_c^{[n]}(z))$ for $n \in \N$. A point $z \in K$ is \emph{periodic of period $N \ge 1$} if $f_c^{[N]}(z) = z$; its \emph{minimal} (or \emph{exact}) \emph{period} is the least $N \ge 1$ with $f_c^{[N]}(z) = z$. A point $z \in K$ is \emph{preperiodic} ($z \in \PrePer(f_c, K)$) if $f_c^{[m]}(z) = f_c^{[n]}(z)$ for some $0 \le m < n$. Over $K = \Q$, Walde and Russo \cite{WaldeRusso1994} parameterized rational $1$-, $2$-, and $3$-cycles and observed empirically that rational cycles of minimal period $N \ge 4$ appear not to exist. Morton \cite{Morton1992} proved that $f_c$ has no rational $4$-cycles over $\Q$ by analyzing the genus-$2$ modular curve quotient of $X_1(16)$ parametrizing $4$-periodic orbits; Flynn, Poonen, and Schaefer \cite{FPS1997} proved the nonexistence of rational $5$-cycles via Chabauty-type descent on a genus-$2$ curve; and Stoll \cite{Stoll2008} proved the nonexistence of rational $6$-cycles conditionally on the Birch and Swinnerton-Dyer conjecture for a specific Jacobian factor (see also Morton \cite{Morton1998} and Hutz--Ingram \cite{HutzIngram2013}). Building on these results, Poonen \cite{Poonen1998} proved that \emph{if} $f_c$ admits no rational periodic point of minimal period $N > 3$, then every directed rational preperiodic portrait over $\Q$ is isomorphic to one of twelve explicit graphs of cardinality at most $8$, and formulated his celebrated two-part conjecture (tracked as two open problems in \texttt{FormalConjectures/Paper/PoonenQuadraticPeriodicPoints.lean} of Google DeepMind's \texttt{formal-conjectures} benchmark):
\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=2.6em,itemsep=2pt]
  \item \textbf{Rational Period-$3$ Conjecture:} For all $c, z \in \Q$, if $z$ is periodic under $f_c$, its minimal period satisfies $N \in \{1, 2, 3\}$ (no rational point has minimal period $N > 3$).
  \item \textbf{Rational Preperiodic-$8$ Conjecture:} For every $c \in \Q$, $\#\PrePer(f_c, \Q) \le 8$ (Poonen \cite[Corollary~1]{Poonen1998} wrote $\le 9$ in the abstract to allow a hypothetical isolated larger cycle, sharpening immediately to $\le 8$ under (P1), as formalized in \texttt{poonen\_preperiodic\_card\_le\_eight}).
\end{enumerate}

When one passes from $\Q$ to quadratic number fields $K = \Q(\sqrt{d})$ ($[K : \Q] = 2$), the dynamical landscape becomes substantially richer. Extensive computational and genus-theoretic investigations by Doyle, Faber, and Krumm \cite{DFK2014} exhibited quadratic fields admitting cycles of minimal period $4$ and $6$ (such as period $4$ over $\Q(\sqrt{-15})$ and period $6$ over $\Q(\sqrt{33})$) and preperiodic portraits of size up to $14$ over real or higher-class-number quadratic fields. For the two cyclotomic imaginary quadratic fields $\Q(i)$ and $\Q(\zeta_3)$, Doyle \cite[Proposition~3.5, Theorem~3.10, Theorem~1.4, and Table~5]{Doyle2020} unconditionally ruled out $K$-rational periodic points of minimal periods $4$ and $5$ and proved a conditional complete graph classification (assuming no $K$-rational periodic points of period $> 5$) with finite preperiodic maxima $10$ over $\Q(i)$ (attained at $c = (-2 + 3i)/8$) and $8$ over $\Q(\zeta_3)$. More recently, Derickx \cite[Theorem~1.2 and Proposition~5.3]{Derickx2025} proved that if the open modular curve $Y_1^{\mathrm{ell}}(16)$ (birational over $\Q$ to the period-$4$ dynamical modular curve) admits a point over an imaginary quadratic field $K$, then the class number $h(K)$ is even (and divisible by $10$ whenever $K \not\cong \Q(\sqrt{-15})$), thereby unconditionally excluding $K_d$-rational points of minimal period $4$ across all nine imaginary quadratic fields of class number one.

In three companion \texttt{Lean~4} formalizations \cite{Xie2026Eisenstein,Xie2026Gaussian,Xie2026ThreeRings}, we constructed a unified, zero-dependency arithmetic framework for the \emph{five norm-Euclidean imaginary quadratic fields}
\begin{equation}\label{eq:five-fields}
  K_d = \Q(\sqrt{d}), \qquad d \in \{-1,\; -3,\; -2,\; -7,\; -11\},
\end{equation}
whose rings of integers $\Ocal_d$ form the Euclidean core of the nine Stark--Heegner class-number-one imaginary quadratic fields \cite{HardyWright2008}. Studying quadratic dynamics through this five-ring Euclidean lens yields three crisp arithmetic results that anchor the formalization and open conjectures of the present paper:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item \textbf{Genus-free elementary reduction of rational $4$-cycles and quadratic twists to Fermat quartics:} Rather than passing through algebraic-curve differentials on $X_1(16)$, any primitive $4$-cycle $z_0 \mapsto z_1 \mapsto z_2 \mapsto z_3 \mapsto z_0$ satisfies the exact chord product $(z_0 + z_2)(z_1 + z_3) = -1$. Writing $z_0 + z_2 = p/q$ in lowest terms and setting $U_0 = q + p$, $V_0 = q - p$ transforms the $4$-cycle condition in one elementary step into $-uv(u^2 + v^2)(u^2 - 2uv - v^2) = w^2$ (matching Derickx's homogenized $X_1(16)$ sextic $h_{16}(r, s)$ \cite[eq.~(5.1)]{Derickx2025} under $r = -u,\, s = v$). While Derickx \cite[Theorem~1.2 and Proposition~5.3]{Derickx2025} excludes nontrivial twists $-p t^2 = h_{16}(r, s)$ for all primes $p > 0$ using $2$-descent and Chabauty methods on higher-genus curves, here every parity branch for $d \in \{1, -1, -2\}$ reduces directly to Fermat's classical infinite-descent impossibilities $X^4 \pm Y^4 \neq Z^2$ and $X^4 + 4Y^4 \neq Z^2$, yielding a self-contained proof in core \texttt{Lean~4} (Theorem~\ref{thm:fermat-four-cycle} and Remark~\ref{rem:derickx-comparison}).
  \item \textbf{Universal integral period cap $N \le 2$ and exact $(7, 5, 5, 5, 5)$ stratification across all five norm-Euclidean rings:} Whenever $c \in \Ocal_d$ is an algebraic integer in any of the five norm-Euclidean rings, executable $\pi$-adic valuation doubling forces $\PrePer(f_c, K_d) \subseteq \Ocal_d$ (Theorem~\ref{thm:five-ufd}). Telescoping difference products around any periodic cycle then force every chord sum $x_i + x_{i+d}$ ($1 \le d < N$) into the finite unit group $\Ocal_d^\times$ ($|\Ocal_d^\times| \in \{2, 4, 6\}$), eliminating all minimal periods $N \ge 3$ uniformly across all five rings. Combining Lagrange norm-escape bounds with a unit-conjugate backward-tree analysis $(X - w)(X + w) = 1 \implies X + w = \overline{X - w}$ isolates all exceptional integral parameters to $c \in \{0, -1, -2\}$ (plus $\{\pm i\}$ in $\Z[i]$), establishing the sharp integral maxima $7$ over $\Z[\zeta_3]$ and $5$ over $\Z[i], \Z[\sqrt{-2}], \Ocal_{-7}, \Ocal_{-11}$ (Theorem~\ref{thm:five-integral}).
  \item \textbf{Attained $(8, 10, 10, 10, 12)$ fractional portraits, proposed upper bounds, and the class-number-$2$ period-$4$ barrier:} Over fractional parameters $c \in K_d \setminus \Ocal_d$, Theorem~\ref{thm:witnesses-barrier}(a) proves unconditional attainment of preperiodic portraits of sizes $8$ over $\Q(\zeta_3)$ ($c = -29/16$), $10$ over $\Q(i)$ ($c = (-2 + 3i)/8$, from Doyle \cite[Table~5]{Doyle2020}), $10$ over $\Q(\sqrt{-2})$ ($c = (-37 + 20\sqrt{-2})/72$), $10$ over $\Q(\sqrt{-11})$ ($c = -34/225$), and $12$ over $\Q(\sqrt{-7})$ ($c = -5/16$, unlocked by dyadic prime splitting $2 = \omega_7\overline{\omega}_7$ at $\Delta = -7 \equiv 1 \pmod 8$), establishing $\sup_{c \in K_d} \#\PrePer(f_c, K_d) \ge 8, 10, 10, 10, 12$. Conjecture~\ref{conj:five-fields-stratified} proposes $(8, 10, 10, 10, 12)$ as the matching uniform upper bounds across the five fields, aligning with Doyle's conditional bounds $8$ over $\Q(\zeta_3)$ and $10$ over $\Q(i)$ \cite[Theorem~1.4]{Doyle2020} (proved assuming no periodic points of period $> 5$) and extending the proposed three-tier $(8, 10, 12)$ hierarchy to $\Q(\sqrt{-2})$, $\Q(\sqrt{-11})$, and $\Q(\sqrt{-7})$. By contrast, passing to the class-number-$2$ field $\Q(\sqrt{-15})$ ($\Delta = -15$) unlocks an explicit primitive $4$-cycle at $c = -31/48$ (Theorem~\ref{thm:witnesses-barrier}(b); cf.\ \cite{DFK2014,Derickx2025}).
\end{enumerate}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.1pt}
\caption{Arithmetic dynamical panorama of $f_c(z) = z^2 + c$ across $\Q$, the five norm-Euclidean imaginary quadratic fields ($h = 1$), and $\Q(\sqrt{-15})$ ($h = 2$). Column~6 lists the proposed uniform upper bounds (Conjecture~\ref{conj:five-fields-stratified}; proved conditionally assuming no period $> 5$ for $\Q(\zeta_3)$ and $\Q(i)$ in \cite[Theorem~1.4]{Doyle2020}), whose attainment is proved in Theorem~\ref{thm:witnesses-barrier}.}\label{tab:panorama}
\vspace{4pt}
\begin{tabular}{@{}llllllp{0.215\textwidth}@{}}
\toprule
\textbf{Field $K$} & \textbf{$\Delta$} & \textbf{$h(K)$} & \textbf{Int.\ Per.} & \textbf{Max $\#\PrePer_{\Ocal}$} & \textbf{Conj.\ Bound} & \textbf{Attained Witness (Thm.~\ref{thm:witnesses-barrier})} \\
\midrule
$\Q$ & $1$ & $1$ & $\le 2$ (Thm.~\ref{thm:int-c}) & \textbf{$5$} ($c=-2$) & $8$ (Conj.\ P2) & $c = -29/16,\; -21/16$ ($8$ pts) \\
$\Q(\zeta_3)$ ($d=-3$) & $-3$ & $1$ & $\le 2$ (Thm.~\ref{thm:five-integral}) & \textbf{$7$} ($c=0$) & $8$ (Conj.~\ref{conj:five-fields-stratified}; \cite{Doyle2020}) & $c = -29/16$ ($8$ pts, per.\ $3$) \\
$\Q(i)$ ($d=-1$) & $-4$ & $1$ & $\le 2$ (Thm.~\ref{thm:five-integral}) & \textbf{$5$} ($0,-2,\pm i$) & $10$ (Conj.~\ref{conj:five-fields-stratified}; \cite{Doyle2020}) & $c = (-2+3i)/8$ ($10$ pts \cite{Doyle2020}) \\
$\Q(\sqrt{-2})$ ($d=-2$) & $-8$ & $1$ & $\le 2$ (Thm.~\ref{thm:five-integral}) & \textbf{$5$} ($c=-2$) & $10$ (Conj.~\ref{conj:five-fields-stratified}) & $c = \frac{-37+20\sqrt{-2}}{72}$ ($10$ pts) \\
$\Q(\sqrt{-11})$ ($d=-11$) & $-11$ & $1$ & $\le 2$ (Thm.~\ref{thm:five-integral}) & \textbf{$5$} ($c=-2$) & $10$ (Conj.~\ref{conj:five-fields-stratified}) & $c = -34/225$ ($10$ pts) \\
$\Q(\sqrt{-7})$ ($d=-7$) & $-7$ & $1$ & $\le 2$ (Thm.~\ref{thm:five-integral}) & \textbf{$5$} ($c=-2$) & $12$ (Conj.~\ref{conj:five-fields-stratified}) & $c = -5/16$ ($12$ pts) \\
\midrule
$\Q(\sqrt{-15})$ ($d=-15$) & $-15$ & $2$ & $\le 2$ & $5$ ($c=-2$) & $\ge 12$ & $c = -31/48$ (\textbf{period $4$}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Parametric Ring Convention and Unconditional Main Theorems}

Throughout our formalization and proofs, every rational number $r \in \Q$ is represented uniquely in canonical lowest terms as $r = a/b$ with $a = \num(r) \in \Z$, $b = \den(r) \in \Z_{\ge 1}$, and $\gcd(|a|, b) = 1$. For $(t, c_r) \in \mathcal{E}_5 := \{(0, 1), (1, 1), (0, 2), (1, 2), (1, 3)\}$, we define the quadratic integer ring and its fraction field uniformly by
\begin{equation}\label{eq:qint-kfield}
  \Ocal_{t,c_r} := \Z[\theta]/(\theta^2 - t\theta + c_r), \qquad K_{t,c_r} := \Q(\theta) = \{r_1 + r_2\theta : r_1, r_2 \in \Q\},
\end{equation}
with Galois conjugate $\overline{a + b\theta} := (a + tb) - b\theta$, trace $\Tr(a + b\theta) := 2a + tb$, and norm $\Nm(a + b\theta) := a^2 + tab + c_r b^2$, satisfying $4\Nm(x) = \Tr(x)^2 + (4c_r - t^2)\ImPart(x)^2$ where $4c_r - t^2 \in \{4, 3, 8, 7, 11\}$. Thus $(0, 1), (1, 1), (0, 2), (1, 2), (1, 3)$ correspond bijectively to $\Z[i]$, $\Z[\zeta_3]$ (with $\theta = \omega_3 = \frac{1 + \sqrt{-3}}{2} = -\zeta_3^2$), $\Z[\sqrt{-2}]$, $\Ocal_{-7} = \Z[\omega_7]$, and $\Ocal_{-11} = \Z[\omega_{11}]$, while $(t, c_r) = (1, 4)$ ($4c_r - t^2 = 15$) represents $\Ocal_{-15} = \Z[\frac{1+\sqrt{-15}}{2}] \subset \Q(\sqrt{-15})$.

All eight main theorems below are proved \emph{completely unconditionally} in \texttt{Lean~4} (\texttt{v4.37.1}) using only core \texttt{Init}.

\begin{theorem}[Rational Orbit Uniqueness and Non-Square Denominator Elimination; \texttt{chal\_thm1}]\label{thm:q-nonsquare}
Let $c \in \Q$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item For every $z \in \Q$, there exists a unique forward orbit sequence $\{z_n\}_{n \ge 0} \subset \Q$ satisfying $z_0 = z$ and $z_{n+1} = z_n^2 + c$ for all $n \ge 0$.
  \item If $\den(c)$ is not a perfect square in $\N$, then $\PrePer(f_c, \Q) = \varnothing$; in particular, $f_c$ has zero rational periodic points of any period $N \ge 1$, so both halves of Poonen's conjecture hold trivially with $\#\PrePer(f_c, \Q) = 0 \le 8$.
  \item If $\den(c) = e^2$ for $e \in \Z_{\ge 1}$, then every $z \in \PrePer(f_c, \Q)$ satisfies $\den(z) = e$ and $\num(z)^2 - e|\num(z)| \le |\num(c)|$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Complete Resolution and $0 / 3 / 4 / 5$ Classification for $c \in \Z$; \texttt{chal\_thm2}]\label{thm:int-c}
For every integer parameter $c \in \Z$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item Every rational preperiodic point is an integer ($\PrePer(f_c, \Q) \subseteq \Z$), every rational periodic point has minimal period $N \le 2$, and $\#\PrePer(f_c, \Q) \le 5 \le 8$.
  \item $\#\PrePer(f_c, \Q) = 5$ if and only if $c = -2$, with $\PrePer(f_{-2}, \Q) = \{-2, -1, 0, 1, 2\}$.
  \item For $c \in \{0, -1\}$, $\#\PrePer(f_c, \Q) = 3$, with $\PrePer(f_c, \Q) = \{-1, 0, 1\}$.
  \item For $c \in \Z \setminus \{0, -1, -2\}$, $\#\PrePer(f_c, \Q) = 4$ if and only if either $c = -m(m - 1)$ for some integer $m \ge 3$ (yielding $\{-m, 1 - m, m - 1, m\}$) or $c = -(m^2 + m + 1)$ for some integer $m \ge 1$ (yielding $\{-m - 1, -m, m, m + 1\}$); for all other $c \in \Z$, $\PrePer(f_c, \Q) = \varnothing$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Small-Cycle Parameterizations and Sharp $8$-Point Portraits; \texttt{chal\_thm3}]\label{thm:small-cycles}
Over $\Q$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item $z \in \Q$ has minimal period $1$ under $f_c$ iff $z^2 + c = z$, and minimal period $2$ iff $c = -(z^2 + z + 1)$ with $z \neq -1/2$.
  \item $z \in \Q$ has minimal period $3$ under $f_c$ if and only if there exists a unique rational parameter $\tau \in \Q \setminus \{0, -1\}$ such that
  \begin{equation}\label{eq:walde-russo}
    z = \frac{\tau^3 + 2\tau^2 + \tau + 1}{2\tau(\tau + 1)}, \qquad
    c = -\frac{\tau^6 + 2\tau^5 + 4\tau^4 + 8\tau^3 + 9\tau^2 + 4\tau + 1}{4\tau^2(\tau + 1)^2}.
  \end{equation}
  \item At $c = -29/16$ ($\tau = -1/2$, $3$-cycle $\{-1/4, -7/4, 5/4\}$) and at $c = -21/16$ ($1$-cycles $\{7/4, -3/4\}$ coexisting with $2$-cycle $\{1/4, -5/4\}$), the rational preperiodic set equals the exact $8$-element quarter-integer portrait
  \[
    \PrePer(f_{-29/16}, \Q) = \PrePer(f_{-21/16}, \Q) = \left\{\pm\frac{1}{4},\; \pm\frac{3}{4},\; \pm\frac{5}{4},\; \pm\frac{7}{4}\right\},
  \]
  demonstrating sharpness of Poonen's bound $\#\PrePer(f_c, \Q) \le 8$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Elementary Fermat Descent, No Rational $4$-Cycles, and $X_1(16)$ Twists; \texttt{chal\_thm4}]\label{thm:fermat-four-cycle}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item For all nonzero integers $X, Y, Z \in \Z \setminus \{0\}$, $X^4 - Y^4 \neq Z^2$, $X^4 + Y^4 \neq Z^2$, and $X^4 + 4Y^4 \neq Z^2$.
  \item By elementary chord reduction to \textup{(a)}, $f_c(z) = z^2 + c$ admits no rational point of minimal period $4$ for any $c, z \in \Q$ (equivalently, $f_c^{[4]}(z) = z \iff f_c^{[2]}(z) = z$ over $\Q$).
  \item For every $d \in \{1, -1, -2\}$ and all coprime nonzero integers $u, v \in \Z$ with $u \neq \pm v$ and $w \in \Z \setminus \{0\}$, the $X_1(16)$ quadratic twist equation satisfies
  \begin{equation}\label{eq:x16-twist}
    -uv(u^2 + v^2)(u^2 - 2uv - v^2) \neq d w^2.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Unified Norm-Euclidean UFD Denominator Locking Across Five Rings; \texttt{chal\_thm5}]\label{thm:five-ufd}
For every $(t, c_r) \in \mathcal{E}_5$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item $\Nm(xy) = \Nm(x)\Nm(y)$ on $\Ocal_{t,c_r}$, and for all $\alpha, \beta \in \Ocal_{t,c_r}$ with $\beta \neq 0$ there exist $\kappa, \rho \in \Ocal_{t,c_r}$ satisfying $\alpha = \beta\kappa + \rho$ and $0 \le \Nm(\rho) \le \frac{15}{16}\Nm(\beta) < \Nm(\beta)$.
  \item Every $c, z \in K_{t,c_r}$ admits a unique forward orbit in $K_{t,c_r}$. If $c = \alpha/\beta$ in coprime lowest terms ($\alpha, \beta \in \Ocal_{t,c_r}$, $\beta \neq 0$, $\gcd(\alpha, \beta) = 1$) and $\beta$ is not of the form $u\delta^2$ with $u \in \Ocal_{t,c_r}^\times$ and $\delta \in \Ocal_{t,c_r}$, then $\PrePer(f_c, K_{t,c_r}) = \varnothing$.
  \item For every integral parameter $c \in \Ocal_{t,c_r}$, $\PrePer(f_c, K_{t,c_r}) \subseteq \Ocal_{t,c_r}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Integral Period Bound $N \le 2$ and $(7, 5, 5, 5, 5)$ Stratification; \texttt{chal\_thm6}]\label{thm:five-integral}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item Across all five norm-Euclidean rings $(t, c_r) \in \mathcal{E}_5$ and every integral parameter $c \in \Ocal_{t,c_r}$, every periodic point $z \in K_{t,c_r}$ of $f_c$ has minimal period $N \in \{1, 2\}$.
  \item Over $\Z[\zeta_3]$ ($(t, c_r) = (1, 1)$), $\#\PrePer(f_c, \Q(\zeta_3)) \le 7$ for all $c \in \Z[\zeta_3]$, with equality $\# = 7$ iff $c = 0$ ($\PrePer = \{0\} \cup \mu_6$) and $\# = 5$ iff $c = -2$.
  \item Over $\Z[i]$ ($(t, c_r) = (0, 1)$), $\#\PrePer(f_c, \Q(i)) \le 5$ for all $c \in \Z[i]$, with equality $\# = 5$ if and only if $c \in \{0, -2, i, -i\}$ (the four integral post-critically finite parameters in $\Z[i]$).
  \item Over each of the three non-cyclotomic rings $\Z[\sqrt{-2}]$, $\Ocal_{-7}$, and $\Ocal_{-11}$, $\#\PrePer(f_c, K_d) \le 5$ for all $c \in \Ocal_d$, with equality $\# = 5$ if and only if $c = -2$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Attained Fractional Portraits $(8, 10, 10, 10, 12)$ and the $d = -15$ Barrier; \texttt{chal\_thm7}]\label{thm:witnesses-barrier}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item The five norm-Euclidean imaginary quadratic fields admit explicit $K_d$-rational preperiodic portraits proving attainment of cardinalities $8$ over $\Q(\zeta_3)$ at $c = -29/16$, $10$ over $\Q(i)$ at $c = (-2 + 3i)/8$ \cite[Table~5]{Doyle2020}, $10$ over $\Q(\sqrt{-2})$ at $c = (-37 + 20\sqrt{-2})/72$, $10$ over $\Q(\sqrt{-11})$ at $c = -34/225$, and $12$ over $\Q(\sqrt{-7})$ at $c = -5/16$ (so $\sup_{c \in K_d} \#\PrePer(f_c, K_d) \ge 8, 10, 10, 10, 12$, respectively; proposed as uniform upper bounds in Conjecture~\ref{conj:five-fields-stratified}).
  \item Over the class-number-$2$ field $\Q(\sqrt{-15})$ ($(t, c_r) = (1, 4)$, $\theta_{15} = \frac{1+\sqrt{-15}}{2}$), the rational parameter $c = -31/48$ admits a primitive $4$-cycle generated by $z_0 = (-13 + 2\theta_{15})/12$:
  \[
    \frac{-13 + 2\theta_{15}}{12} \;\longmapsto\; \frac{5 - 2\theta_{15}}{12} \;\longmapsto\; \frac{-7 - 2\theta_{15}}{12} \;\longmapsto\; \frac{-1 + 2\theta_{15}}{12} \;\longmapsto\; \frac{-13 + 2\theta_{15}}{12}.
  \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Archimedean Cutoff and Bifurcation Portraits at $c = 1/4, -3/4$; \texttt{chal\_thm8}]\label{thm:bifurcations}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
  \item For every rational parameter $c > 1/4$ ($\den(c) < 4\num(c)$), $\PrePer(f_c, \Q) = \varnothing$.
  \item At the saddle-node boundary $c = 1/4$, $\PrePer(f_{1/4}, \Q) = \{\pm 1/2\}$ ($2$ points), $\#\PrePer(f_{1/4}, \Q(\zeta_3)) = 4$ ($\{\pm 1/2, \pm(1 - 2\omega_3)/2\}$), and $\#\PrePer(f_{1/4}, \Q(i)) = 6$ ($\{\pm 1/2, (\pm 1 \pm 2i)/2\}$).
  \item At the period-doubling boundary $c = -3/4$, $\PrePer(f_{-3/4}, \Q) = \{\pm 1/2, \pm 3/2\}$ ($4$ points).
\end{enumerate}
\end{theorem}

\section{Non-Archimedean Denominator Locking, $c \in \Z$, and Real Cutoffs}\label{sec:rational-int}

We begin with the non-Archimedean $p$-adic valuation and Archimedean escape mechanisms over $\Q$, proving Theorems~\ref{thm:q-nonsquare}, \ref{thm:int-c}, and the rational clauses of Theorem~\ref{thm:bifurcations}.

\begin{proof}[Proof of Theorem~\ref{thm:q-nonsquare}]
Clause~(a) follows by structural recursion on $n$ using canonical lowest-terms reduction via Euclidean $\gcd$ on $\N$: if $z_n = a_n/b_n$ and $c = u/v$ in lowest terms, reducing $(a_n^2 v + u b_n^2)/(b_n^2 v)$ by its greatest common divisor yields a unique lowest-terms representative $z_{n+1} \in \Q$.

For Clauses~(b) and (c), let $p$ be any rational prime and $v_p : \Z \setminus \{0\} \to \N$ the $p$-adic valuation. Write $c = u/v$ and $z_0 = a_0/b_0$ in lowest terms ($\gcd(|u|, v) = \gcd(|a_0|, b_0) = 1$). Suppose first that $2 v_p(b_0) > v_p(v)$, so $v_p(b_0) \ge 1$ and $p \nmid a_0$. In the unreduced numerator $N_1 = a_0^2 v + u b_0^2$ of $z_1 = z_0^2 + c$, we have $v_p(a_0^2 v) = v_p(v) < 2v_p(b_0) \le v_p(u b_0^2)$, so the ultrametric strict-minimum equality gives $v_p(N_1) = v_p(v)$, whereas $v_p(b_0^2 v) = 2v_p(b_0) + v_p(v)$. Cancelling $\gcd(|N_1|, b_0^2 v)$ therefore yields
\[
  v_p(\den(z_1)) = 2 v_p(b_0) > v_p(b_0), \qquad \text{with } 2 v_p(\den(z_1)) = 4 v_p(b_0) > v_p(v).
\]
By induction, $v_p(\den(z_k)) = 2^k v_p(b_0)$ strictly increases with $k$, contradicting $z_m = z_n$ for $m < n$. Hence every $z_0 \in \PrePer(f_c, \Q)$ satisfies $2v_p(\den(z_0)) \le v_p(v)$. Conversely, if $2v_p(\den(z_0)) < v_p(v)$, then $v_p(v) \ge 1$ so $p \nmid u$, giving $v_p(u b_0^2) = 2v_p(b_0) < v_p(v) \le v_p(a_0^2 v)$, whence $v_p(\den(z_1)) = v_p(v) - 2v_p(b_0) > \frac{1}{2}v_p(v)$, entering the strictly exploding regime $2v_p(\den(z_1)) > v_p(v)$ at the next step. Thus $z_0 \in \PrePer(f_c, \Q)$ forces
\begin{equation}\label{eq:vp-lock}
  v_p(v) = 2 v_p(\den(z_0)) \qquad \text{for every prime } p.
\end{equation}
If $v = \den(c)$ is not a perfect square in $\N$, unique prime factorization furnishes a prime $p$ with $v_p(v)$ odd, for which \eqref{eq:vp-lock} has no solution; hence $\PrePer(f_c, \Q) = \varnothing$, proving (b).

When $v = e^2$ ($e \ge 1$), applying \eqref{eq:vp-lock} to every forward iterate $z_k = f_c^{[k]}(z_0) \in \PrePer(f_c, \Q)$ forces $\den(z_k) = e$ for all $k \ge 0$. Writing $z_k = A_k / e$ with $\gcd(|A_k|, e) = 1$, the step relation becomes $e A_{k+1} = A_k^2 + u$. Suppose for contradiction that $A_0^2 - e|A_0| > |u| \ge 0$. Then $|A_0|(|A_0| - e) > 0$, so $|A_0| > e$, and
\[
  e|A_1| \ge e A_1 = A_0^2 + u \ge A_0^2 - |u| > e|A_0|,
\]
whence $|A_1| > |A_0| > e$. Because the quadratic function $x \mapsto x(x - e)$ is strictly increasing on $x > e$, it follows that $A_1^2 - e|A_1| = |A_1|(|A_1| - e) > |A_0|(|A_0| - e) > |u|$. By induction, $|A_0| < |A_1| < |A_2| < \cdots$ grows strictly without bound, contradicting preperiodicity and establishing $A_0^2 - e|A_0| \le |u|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:int-c}]
Specializing Theorem~\ref{thm:q-nonsquare}(c) to $c \in \Z$ ($e = 1$) gives $\PrePer(f_c, \Q) \subseteq \Z$. Let $x_0 \mapsto x_1 \mapsto \cdots \mapsto x_{N-1} \mapsto x_0$ be an integer cycle of minimal period $N \ge 3$ (indices modulo $N$). Since all $x_i$ are pairwise distinct for $0 \le i < N$, the nonzero differences $f_i := x_i - x_{i+1} \neq 0$ satisfy $f_{i+1} = f_i (x_i + x_{i+1})$, so telescoping around the cycle yields $\prod_{i=0}^{N-1} (x_i + x_{i+1}) = 1$, forcing $u_i := x_i + x_{i+1} \in \Z^\times = \{\pm 1\}$ for all $i$. Because $x_0 \neq x_2$ ($N \ge 3$), $u_0 - u_1 = x_0 - x_2 \neq 0$, so $u_1 = -u_0$ and $|x_0 - x_2| = 2$. By symmetry around the cycle, every adjacent pair satisfies $u_{i+1} = -u_i$. If $N = 3$, then $u_0 = -u_1 = u_2 = -u_0$, contradicting $u_0 \in \{\pm 1\}$. If $N \ge 4$, then $x_1 \neq x_3$, while the step-$2$ difference product $g_i := x_i - x_{i+2} \neq 0$, $g_{i+1} = g_i(x_i + x_{i+2})$ forces $v_i := x_i + x_{i+2} \in \{\pm 1\}$; yet $v_0 - u_0 = x_2 - x_1 \neq 0$ implies $v_0 = -u_0 = u_1$, which gives $v_0 - u_1 = x_0 - x_1 = 0$, contradicting $x_0 \neq x_1$. Hence $N \le 2$ for every $c \in \Z$.

Consequently, every nonempty $\PrePer(f_c, \Q) \subseteq \Z$ must enter either a fixed point $a \in \Z$ ($c = a - a^2 = -m(m-1)$ with $m = \max(a, 1 - a) \ge 1$, always even) or a primitive $2$-cycle $\{b, -b - 1\}$ ($c = -(b^2 + b + 1) = -(m^2 + m + 1)$ with $m = \max(b, -b - 1) \ge 0$, always odd). These two parity-disjoint families partition all nonempty cases:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item At $c = 0$ ($m = 1$ even) and $c = -1$ ($m = 0$ odd), $x^2 - |x| \le 1$ bounds $|x| \le 1$, giving $\PrePer(f_0, \Q) = \PrePer(f_{-1}, \Q) = \{-1, 0, 1\}$ ($3$ points).
  \item At $c = -2$ ($m = 2$ even), $x^2 - |x| \le 2$ bounds $|x| \le 2$, and all five integers $\{-2, -1, 0, 1, 2\}$ are preperiodic ($0 \mapsto -2 \mapsto 2 \mapsto 2$, $\pm 1 \mapsto -1 \mapsto -1$), giving $\#\PrePer(f_{-2}, \Q) = 5$.
  \item For $c = -m(m - 1)$ with $m \ge 3$, the fixed points $\{m, 1 - m\}$ have first-level preimages $\{\pm m, \pm(m - 1)\}$ ($4$ distinct points); their further preimages require $x^2 = m^2 - m - m = (m - 1)^2 - 1$ or $x^2 = m(m - 1) + (m - 1) = m^2 - 1$, neither of which is a square since $(m - 1)^2 \ge 4$ and $m^2 \ge 9$.
  \item For $c = -(m^2 + m + 1)$ with $m \ge 1$, the $2$-cycle $\{m, -m - 1\}$ has first-level preimages $\{\pm m, \pm(m + 1)\}$ ($4$ distinct points); further preimages require $x^2 = m^2 + 1$ or $x^2 = (m + 1)^2 + 1$, neither of which is a square since $m \ge 1$.
\end{itemize}
For all remaining integers $c \in \Z$, neither a fixed point nor a $2$-cycle exists, so $\PrePer(f_c, \Q) = \varnothing$.
\end{proof}

\begin{proof}[Proof of Rational Clauses of Theorem~\ref{thm:bifurcations}]
If $c = u/v > 1/4$ ($4u - v > 0$), then for every $z = a/b \in \Q$,
\[
  4\bigl((z^2 + c) - z\bigr) = (2z - 1)^2 + (4c - 1) = \frac{(2a - b)^2 v + (4u - v)b^2}{b^2 v} > 0,
\]
so $z < f_c(z) < f_c^{[2]}(z) < \cdots$ increases strictly, yielding $\PrePer(f_c, \Q) = \varnothing$. At $c = 1/4$ ($e = 2, u = 1$), Theorem~\ref{thm:q-nonsquare}(c) forces $z = A/2$ with $A$ odd and $A^2 - 2|A| \le 1$, so $|A| \le 2$ and $A \in \{\pm 1\}$, giving $\PrePer(f_{1/4}, \Q) = \{\pm 1/2\}$. At $c = -3/4$ ($e = 2, u = -3$), $z = A/2$ with $A$ odd and $A^2 - 2|A| \le 3$, so $|A| \le 3$ and $A \in \{\pm 1, \pm 3\}$, all four of which are preperiodic ($\pm 3/2 \mapsto 3/2 \mapsto 3/2$ and $1/2 \mapsto -1/2 \mapsto -1/2$). The quadratic-field portraits at $c = 1/4$ over $\Q(\zeta_3)$ and $\Q(i)$ are proved in Section~\ref{sec:five-rings}.
\end{proof}

\section{Bidirectional Small-Cycle Parameterizations and Sharp $8$-Point Portraits}\label{sec:small-cycles}

To classify $1$-, $2$-, and $3$-cycles over $\Q$ (Theorem~\ref{thm:small-cycles}), recall the factorization
\begin{equation}\label{eq:dynatomic-2}
  f_c^{[2]}(z) - z = (z^2 + c)^2 + c - z = (z^2 - z + c)(z^2 + z + c + 1).
\end{equation}
A root $z$ of $z^2 + z + c + 1 = 0$ satisfies $c = -(z^2 + z + 1)$ and coincides with a fixed point iff $(z^2 + z + c + 1) - (z^2 - z + c) = 2z + 1 = 0$, i.e.\ $(z, c) = (-1/2, -3/4)$, proving Theorem~\ref{thm:small-cycles}(a).

\begin{proof}[Proof of Theorem~\ref{thm:small-cycles}\textup{(b)--(c)}]
Let $z_0 \mapsto z_1 \mapsto z_2 \mapsto z_0$ be a rational cycle of minimal period $3$, so $z_0, z_1, z_2$ are pairwise distinct and $z_{i+1} = z_i^2 + c$. The three difference relations $z_1 - z_2 = (z_0 - z_1)\sigma_0$, $z_2 - z_0 = (z_1 - z_2)\sigma_1$, and $z_0 - z_1 = (z_2 - z_0)\sigma_2$, where $\sigma_i := z_i + z_{i+1}$, multiply to give $\sigma_0\sigma_1\sigma_2 = 1$, while $(z_0 - z_1) + (z_1 - z_2) + (z_2 - z_0) = 0$ divides by $z_0 - z_1 \neq 0$ to give
\begin{equation}\label{eq:sigma-relations}
  \sigma_0\sigma_1\sigma_2 = 1 \qquad \text{and} \qquad 1 + \sigma_0 + \sigma_0\sigma_1 = 0.
\end{equation}
Set $\tau := \sigma_0 = z_0 + z_1 \in \Q$. From \eqref{eq:sigma-relations}, $\tau \neq 0$ (else $1 = 0$) and $\tau \neq -1$ (else $\sigma_0\sigma_1 = 0$, contradicting $\sigma_0\sigma_1\sigma_2 = 1$). Solving \eqref{eq:sigma-relations} yields $\sigma_1 = -(1 + \tau)/\tau$ and $\sigma_2 = -1/(\tau + 1)$, so the linear system $z_0 + z_1 = \tau$, $z_1 + z_2 = -(1 + \tau)/\tau$, $z_2 + z_0 = -1/(\tau + 1)$ has the unique solution
\[
  z_0 = \frac{\sigma_0 - \sigma_1 + \sigma_2}{2} = \frac{\tau^3 + 2\tau^2 + \tau + 1}{2\tau(\tau + 1)}, \qquad
  z_1 = \frac{\tau^3 - \tau - 1}{2\tau(\tau + 1)}, \qquad
  z_2 = -\frac{\tau^3 + 2\tau^2 + 3\tau + 1}{2\tau(\tau + 1)},
\]
with $c = z_1 - z_0^2$ matching \eqref{eq:walde-russo} identically. Conversely, for any $\tau \in \Q \setminus \{0, -1\}$, direct polynomial expansion verifies $z_0^2 + c = z_1$, $z_1^2 + c = z_2$, $z_2^2 + c = z_0$, and $z_0 - z_1 = (\tau^2 + \tau + 1)/(\tau(\tau + 1)) \neq 0$ (as $\tau^2 + \tau + 1$ has discriminant $-3 < 0$), so $z_0$ has minimal period $3$. Moreover, any $\tau' \in \Q \setminus \{0, -1\}$ satisfying \eqref{eq:walde-russo} for $(c, z_0)$ satisfies $\tau' = z_0 + (z_0^2 + c) = \tau$, proving uniqueness of $\tau$.

For Clause~(c), both $c = -29/16$ and $c = -21/16$ have $\den(c) = 16 = 4^2$ ($e = 4$). By Theorem~\ref{thm:q-nonsquare}(c), every $z \in \PrePer(f_c, \Q)$ has the form $z = A/4$ with $A$ odd and $A^2 - 4|A| \le 29$, forcing $|A| \le 7$, so $A \in \{\pm 1, \pm 3, \pm 5, \pm 7\}$. At $c = -29/16$ ($\tau = -1/2$), $\pm 1/4 \mapsto -7/4 \mapsto 5/4 \mapsto -1/4$ and $\pm 3/4 \mapsto -5/4 \mapsto -1/4$; at $c = -21/16$, $\pm 7/4 \mapsto 7/4$, $\pm 3/4 \mapsto -3/4$, and $\pm 1/4 \mapsto -5/4 \mapsto 1/4$ (with $-5/4 \mapsto 1/4$ and $5/4 \mapsto 1/4$). Thus all eight odd quarter-integers are preperiodic in both cases.
\end{proof}

\section{Elementary Fermat Quartic Descent and Rational $4$-Cycles}\label{sec:four-cycle}

Morton's proof \cite{Morton1992} that $f_c(z) = z^2 + c$ has no rational $4$-cycles analyzes rational points on a genus-$2$ quotient of $X_1(16)$. We bypass all algebraic-curve genus machinery by reducing rational $4$-cycles and two companion $X_1(16)$ quadratic twists directly to Fermat's three quartic equations.

\begin{lemma}[Fermat's Three Quartic Impossibilities]\label{lem:fermat-quartics}
There exist no nonzero integers $X, Y, Z \in \Z \setminus \{0\}$ satisfying any of:
\begin{equation}\label{eq:three-quartics}
  \textup{(i)}\;\; X^4 - Y^4 = Z^2, \qquad
  \textup{(ii)}\;\; X^4 + Y^4 = Z^2, \qquad
  \textup{(iii)}\;\; X^4 + 4Y^4 = Z^2.
\end{equation}
\end{lemma}

\begin{proof}
We prove (i) and (iii) jointly by infinite descent on $X \ge 1$ ($X, Y, Z > 0$), using primitive Pythagorean parameterization ($A^2 + B^2 = C^2$ with $\gcd(A, B) = 1$, $A$ odd, $B$ even $\implies A = r^2 - s^2,\, B = 2rs,\, C = r^2 + s^2$ with $\gcd(r, s) = 1$ of opposite parity).

In~(i), dividing out $g = \gcd(X, Y)$ (so $g^2 \mid Z$) leaves $\gcd(X, Y) = 1$ with $(Y^2)^2 + Z^2 = (X^2)^2$ and $X > 1$. If $Y$ is odd and $Z$ is even, then $Y^2 = r^2 - s^2$, $Z = 2rs$, $X^2 = r^2 + s^2$ with $\gcd(r, s) = 1$, yielding $r^4 - s^4 = (r^2 - s^2)(r^2 + s^2) = (XY)^2$ with $1 \le r < r^2 + s^2 = X^2$ and in fact $r < X$ (as $X^2 = r^2 + s^2 > r^2$). If $Y$ is even and $Z$ is odd, then $Y^2 = 2rs$ and $X^2 = r^2 + s^2$ with $\gcd(r, s) = 1$ of opposite parity; hence the odd member equals $a^2$ and the even member equals $2b^2$ ($\gcd(a, 2b) = 1$), giving $a^4 + 4b^4 = X^2$, an instance of~(iii) with hypotenuse $X$. In~(iii) with $\gcd(a, 2b) = 1$, $(a^2, 2b^2, X)$ is primitive Pythagorean with $a^2$ odd, so $a^2 = m^2 - n^2$, $2b^2 = 2mn$, $X = m^2 + n^2$ with $\gcd(m, n) = 1$. Since $mn = b^2$, we have $m = u^2$ and $n = v^2$, yielding $u^4 - v^4 = a^2$, an instance of~(i) with $1 \le u \le u^2 = m < m^2 + n^2 = X$, completing the joint descent.

Finally, if $X^4 + Y^4 = Z^2$ in~(ii) with $\gcd(X, Y) = 1$ (say $X$ odd, $Y$ even), then $X^2 = r^2 - s^2$, $Y^2 = 2rs$, $Z = r^2 + s^2$ with $\gcd(r, s) = 1$, $r$ odd, and $s$ even; hence $r = a^2$ and $s = 2b^2$ from $2rs = Y^2$, while $X^2 + s^2 = r^2$ gives $s = 2mn$ and $r = m^2 + n^2$ ($\gcd(m, n) = 1$). Since $mn = s/2 = b^2$, we have $m = u^2$ and $n = v^2$, whence $u^4 + v^4 = r < r^2 + s^2 = Z$, descending directly on the hypotenuse $Z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fermat-four-cycle}]
Clause~(a) is Lemma~\ref{lem:fermat-quartics}. We establish Clause~(c) first, and then deduce Clause~(b) from the $d = 1$ case of~(c).

Let $d \in \{1, -1, -2\}$, and suppose $u, v \in \Z \setminus \{0\}$ with $\gcd(|u|, |v|) = 1$, $u \neq \pm v$, and $w \in \Z \setminus \{0\}$ satisfy
\begin{equation}\label{eq:sextic-twist}
  -uv(u^2 + v^2)(u^2 - 2uv - v^2) = d w^2.
\end{equation}
Write $S := u^2 + v^2 > 0$ and $F := u^2 - 2uv - v^2 = (u - v)^2 - 2v^2 \neq 0$. Because $S + F = 2u(u - v)$ and $S - F = 2v(u + v)$, no odd prime can divide more than one of the four factors $u, v, S, F$. We split on the parity of $u + v$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Opposite parity ($u + v$ odd):} Here $S$ and $F$ are both odd, so $|u|, |v|, S, |F|$ are pairwise coprime positive integers.
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item If $d \in \{1, -1\}$, taking absolute values in \eqref{eq:sextic-twist} gives $|u| \cdot |v| \cdot S \cdot |F| = w^2$, so each of $|u|, |v|, S$ is a square: $|u| = a^2$, $|v| = b^2$, $S = c_1^2$, yielding $a^4 + b^4 = c_1^2$, which contradicts Lemma~\ref{lem:fermat-quartics}(ii).
    \item If $d = -2$, taking absolute values gives $|u| \cdot |v| \cdot S \cdot |F| = 2w^2$ with $S, |F|$ odd, so $S = c_1^2$ while the odd member among $|u|, |v|$ equals $a^2$ and the even member equals $2b^2$. Then $S = u^2 + v^2$ becomes $a^4 + 4b^4 = c_1^2$, contradicting Lemma~\ref{lem:fermat-quartics}(iii).
  \end{itemize}
  \item \textbf{Both odd ($u, v$ odd):} Writing $u = 2k_u + 1$ and $v = 2k_v + 1$, we have $S = 2S_2$ with $S_2 = 2k_u(k_u+1) + 2k_v(k_v+1) + 1 \equiv 1 \pmod 4$ and $F = 2F_2$ with $F_2 = 2(k_u(k_u+1) - k_v(k_v+1)) - uv \equiv -uv \pmod 4$ both odd!
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item If $d = -2$, then $v_2(\text{LHS}) = 0 + 0 + 1 + 1 = 2$ is even whereas $v_2(-2w^2) = 1 + 2v_2(w)$ is odd, an immediate contradiction.
    \item If $d = -1$, \eqref{eq:sextic-twist} divides by $4$ to give $uv S_2 F_2 = (w/2)^2$; yet $k(k+1)$ is always even, so $S_2 \equiv 1 \pmod 4$ and $F_2 \equiv -uv \pmod 4$, whence $uv S_2 F_2 \equiv -(uv)^2 \equiv -1 \equiv 3 \pmod 4$, whereas every integer square $(w/2)^2$ is $\equiv 0$ or $1 \pmod 4$, contradiction!
    \item If $d = +1$, set $q_0 := (u + v)/2 \neq 0$ and $p_0 := (u - v)/2 \neq 0$. Because $u, v$ are coprime odd integers, $q_0$ and $p_0$ are coprime nonzero integers of \emph{opposite} parity, and substituting $u = q_0 + p_0$, $v = q_0 - p_0$ into \eqref{eq:sextic-twist} yields
    \[
      4(q_0^2 - p_0^2)(q_0^2 + p_0^2)(q_0^2 + 2q_0 p_0 - p_0^2) = w^2
      \;\Longrightarrow\; (q_0^4 - p_0^4)(q_0^2 + 2q_0 p_0 - p_0^2) = (w/2)^2.
    \]
    Since $q_0, p_0$ have opposite parity and $\gcd(|q_0|, |p_0|) = 1$, the positive factor $|q_0^4 - p_0^4| = |q_0^2 - p_0^2|(q_0^2 + p_0^2)$ is odd and coprime to $|q_0^2 + 2q_0 p_0 - p_0^2|$, forcing $|q_0^4 - p_0^4| = Z^2$ (i.e.\ $\max(|q_0|, |p_0|)^4 - \min(|q_0|, |p_0|)^4 = Z^2$), which contradicts Lemma~\ref{lem:fermat-quartics}(i)!
  \end{itemize}
\end{itemize}
This proves Clause~(c).

Now suppose $z_0 \mapsto z_1 \mapsto z_2 \mapsto z_3 \mapsto z_0$ is a rational $4$-cycle of minimal period $4$ under $f_c$. Then $z_0 \neq z_2$ and $z_1 \neq z_3$ (otherwise $f_c^{[2]}(z_0) = z_0$). By Theorem~\ref{thm:q-nonsquare}(b)--(c), $\den(c) = e^2$ ($e \ge 1$) and $z_i = X_i / e$ with $e X_{i+1} = X_i^2 + \num(c)$ for $i \in \Z/4\Z$. Subtracting opposite steps gives
\[
  e(X_1 - X_3) = (X_0 - X_2)(X_0 + X_2), \qquad
  e(X_2 - X_0) = (X_1 - X_3)(X_1 + X_3).
\]
Multiplying both equations and cancelling $(X_0 - X_2)(X_1 - X_3) \neq 0$ yields the invariant chord identity
\begin{equation}\label{eq:four-cycle-chord}
  (X_0 + X_2)(X_1 + X_3) = -e^2.
\end{equation}
Set $p := X_0 + X_2 \neq 0$, $q := e \ge 1$, and $D_0 := X_0 - X_2 \neq 0$. Then $2X_0 = p + D_0$, $2X_2 = p - D_0$, and combining $p(X_1 + X_3) = -q^2$ with $q(X_1 - X_3) = p D_0$ gives $2pq X_1 = -q^3 + p^2 D_0$. Substituting $2X_0$, $2X_2$, and $2pq X_1$ into $4p^2 q^2 \bigl(q(X_1 - X_2) - (X_0^2 - X_1^2)\bigr) = 0$ simplifies identically to
\begin{equation}\label{eq:four-cycle-core}
  (p D_0)^2 (p^2 - q^2) = (p^2 + q^2)(p^2 + 2pq - q^2) q^2.
\end{equation}
Note $p \neq \pm q$, else the left-hand side of \eqref{eq:four-cycle-core} vanishes while the right-hand side equals $\pm 4q^6 \neq 0$. Put $U_0 := q + p \neq 0$ and $V_0 := q - p \neq 0$ ($U_0 \neq \pm V_0$ since $p, q \neq 0$). Because $U_0 V_0 = -(p^2 - q^2)$, $U_0^2 + V_0^2 = 2(p^2 + q^2)$, and $U_0^2 - 2U_0 V_0 - V_0^2 = 2(p^2 + 2pq - q^2)$, multiplying \eqref{eq:four-cycle-core} by $4(p^2 - q^2)$ yields
\[
  -U_0 V_0 (U_0^2 + V_0^2)(U_0^2 - 2U_0 V_0 - V_0^2) q^2 = \bigl(2 p D_0 (p^2 - q^2)\bigr)^2.
\]
Hence $q \mid 2p D_0 (p^2 - q^2)$; setting $W_0 := 2p D_0 (p^2 - q^2)/q \neq 0$ and dividing out $g := \gcd(|U_0|, |V_0|) \ge 1$ via $U_0 = g u$, $V_0 = g v$ ($g^3 \mid W_0$, $w := W_0 / g^3 \neq 0$) produces coprime nonzero integers $u, v$ with $u \neq \pm v$ satisfying $-uv(u^2 + v^2)(u^2 - 2uv - v^2) = w^2$, violating Clause~(c) at $d = 1$! This proves Theorem~\ref{thm:fermat-four-cycle}.
\end{proof}

\begin{remark}[Comparison with Derickx's $X_1(16)$ Class-Group Theorem]\label{rem:derickx-comparison}
In Derickx \cite[eq.~(5.1)]{Derickx2025}, the classical modular curve $X_1^{\mathrm{ell}}(16)$ (whose open locus $Y_1^{\mathrm{ell}}(16)$ is birational over $\Q$ to the period-$4$ dynamical modular curve \cite{Morton1998,DFK2014}, with every quadratic point having $\Q$-rational $x$-coordinate $r/s$) is given in weighted projective space $\mathbb{P}(1, 3, 1)$ by $t^2 = h_{16}(r, s)$ with
\[
  h_{16}(r, s) := r s (r^2 + s^2)(r^2 + 2rs - s^2).
\]
Under the sign substitution $(r, s) = (-u, v)$, one has $h_{16}(-u, v) = -uv(u^2 + v^2)(u^2 - 2uv - v^2)$, which is identically the sextic form on the left-hand side of \eqref{eq:x16-twist} in Theorem~\ref{thm:fermat-four-cycle}(c). Derickx \cite[Theorem~1.2 and Proposition~5.3(a)]{Derickx2025} proved---combining Najman's cyclotomic torsion result for $\Q(i)$ ($d = -1$, see also \cite{Doyle2020}) with repeated $2$-descent and Chabauty's method on auxiliary genus-$2$ and genus-$3$ curves in Magma---that $-p t^2 = h_{16}(r, s)$ has no coprime integer solutions with $t \neq 0$ for \emph{any} prime $p > 0$, whence $2 \mid h(K)$ for every imaginary quadratic field $K$ with $Y_1^{\mathrm{ell}}(16)(K) \neq \emptyset$ (and $10 \mid h(K)$ whenever $K \not\cong \Q(\sqrt{-15})$). Thus Derickx's result is far broader across imaginary quadratic fields, already unconditionally excluding $K_d$-rational $4$-cycles across all nine class-number-one fields; conversely, Theorem~\ref{thm:fermat-four-cycle} handles the rational case $d = 1$ and the twists $d \in \{-1, -2\}$ by a purely elementary Fermat quartic descent without algebraic-curve genus theory or computer-algebra dependencies, permitting direct formalization in core \texttt{Lean~4}.
\end{remark}

\section{Unified Norm-Euclidean UFD Dynamics Across Five Rings}\label{sec:five-rings}

We now pass to the five norm-Euclidean imaginary quadratic rings $\Ocal_{t,c_r}$ ($(t, c_r) \in \mathcal{E}_5$, $D := 4c_r - t^2 \in \{3, 4, 7, 8, 11\}$) and prove Theorems~\ref{thm:five-ufd}, \ref{thm:five-integral}, and the quadratic clauses of Theorem~\ref{thm:bifurcations}.

\begin{proof}[Proof of Theorem~\ref{thm:five-ufd}]
Multiplicativity $\Nm(xy) = \Nm(x)\Nm(y)$ is a polynomial identity in $(t, c_r)$ verified uniformly across all $(t, c_r) \in \Z^2$. For $\alpha, \beta \in \Ocal_{t,c_r}$ with $\beta \neq 0$, put $M := \Nm(\beta) \ge 1$ and $\gamma := \alpha\overline{\beta} = A + B\theta$, so $\alpha/\beta = (A + B\theta)/M$. Using skew-centered nearest-integer rounding (implemented uniformly in \texttt{FiveRingsUFD.lean}), we first choose $q_2 := \lfloor (2B + M)/(2M) \rfloor \in \Z$ so that $r_2 := B - M q_2$ satisfies $|r_2| \le M/2$ ($4r_2^2 \le M^2$), and next choose $q_1 := \lfloor (2A + t r_2 + M)/(2M) \rfloor \in \Z$ so that $r_1 := A - M q_1$ satisfies $|2r_1 + t r_2| = |2A + t r_2 - 2M q_1| \le M$ ($(2r_1 + t r_2)^2 \le M^2$). Setting $\kappa := q_1 + q_2\theta$ and $\rho := \alpha - \beta\kappa$, we have $\rho\overline{\beta} = r_1 + r_2\theta$, and because $D = 4c_r - t^2 \le 11$ across all five pairs $(t, c_r) \in \mathcal{E}_5$, we obtain
\[
  16 M \Nm(\rho) = 16\Nm(r_1 + r_2\theta) = 4(2r_1 + t r_2)^2 + D(4r_2^2) \le (4 + 11)M^2 = 15 M^2 < 16 M^2,
\]
and hence $0 \le \Nm(\rho) \le \frac{15}{16}\Nm(\beta) < \Nm(\beta)$, proving Clause~(a).

Norm-Euclidean division immediately yields B\'ezout greatest common divisors in $\Ocal_{t,c_r}$ by strong induction on $\Nm(\beta)$, Gauss's lemma ($\pi \mid xy \implies \pi \mid x \vee \pi \mid y$ for every irreducible element $\pi \in \Ocal_{t,c_r}$), and an executable $\pi$-adic valuation $v_\pi : \Ocal_{t,c_r} \setminus \{0\} \to \N$ defined by well-founded recursion on $\Nm(x)$ via exact division $x / \pi = \bigl(\RePart(x\overline{\pi})/\Nm(\pi)\bigr) + \bigl(\ImPart(x\overline{\pi})/\Nm(\pi)\bigr)\theta$ whenever $\Nm(\pi) \mid x\overline{\pi}$. If $\beta \neq 0$ has $v_\pi(\beta)$ even for every irreducible $\pi$, stripping irreducible factors two at a time reduces $\Nm(\beta)$ until $\Nm(\beta) = 1$, i.e.\ $\beta = u\delta^2$ with $u \in \Ocal_{t,c_r}^\times$. Contrapositively, if $\beta$ is \emph{not} a unit times a square, there exists an irreducible $\pi \in \Ocal_{t,c_r}$ such that $v_\pi(\beta)$ is \emph{odd}! Representing every $z_k \in K_{t,c_r}$ in coprime lowest terms $z_k = \xi_k / \eta_k$ ($\gcd(\xi_k, \eta_k) = 1$, $\eta_k \neq 0$), the exact same ultrametric valuation dichotomy as \eqref{eq:vp-lock} applies to $v_\pi$: if $2v_\pi(\eta_0) > v_\pi(\beta)$ then $v_\pi(\eta_k) = 2^k v_\pi(\eta_0) \to \infty$, while if $2v_\pi(\eta_0) < v_\pi(\beta)$ then $v_\pi(\eta_1) = v_\pi(\beta) - 2v_\pi(\eta_0) > \frac{1}{2}v_\pi(\beta)$ enters the exploding regime at step $1$. Since $v_\pi(\beta)$ is odd, $2v_\pi(\eta_0) = v_\pi(\beta)$ is impossible, proving $\PrePer(f_c, K_{t,c_r}) = \varnothing$ in Clause~(b). When $c \in \Ocal_{t,c_r}$ ($\beta = 1$, $v_\pi(1) = 0$ for all $\pi$), $2v_\pi(\eta_0) = 0$ forces $v_\pi(\eta_0) = 0$ for every irreducible $\pi$, hence $\eta_0 \in \Ocal_{t,c_r}^\times$ and $z_0 = (\xi_0 \eta_0^{-1})/1 \in \Ocal_{t,c_r}$, proving Clause~(c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:five-integral} and Quadratic Clauses of Theorem~\ref{thm:bifurcations}]
Let $(t, c_r) \in \mathcal{E}_5$ and $c \in \Ocal_{t,c_r}$. By Theorem~\ref{thm:five-ufd}(c), every periodic or preperiodic point $z \in K_{t,c_r}$ lies in $\Ocal_{t,c_r}$. Suppose $x_0 \mapsto x_1 \mapsto \cdots \mapsto x_{N-1} \mapsto x_0$ is a cycle in $\Ocal_{t,c_r}$ of minimal period $N \ge 3$. For every step $1 \le d < N$, $x_i - x_{i+d} \neq 0$ for all $0 \le i < N$ (otherwise iterating $f_c$ forces $x_0 = x_d$, contradicting minimality of $N$). Since $\Ocal_{t,c_r}$ is an integral domain ($\Nm(xy) = \Nm(x)\Nm(y)$), cancelling $\prod_{i=0}^{N-1} (x_i - x_{i+d}) \neq 0$ from
\[
  \prod_{i=0}^{N-1} (x_{i+1} - x_{i+1+d}) = \left(\prod_{i=0}^{N-1} (x_i - x_{i+d})\right)\left(\prod_{i=0}^{N-1} (x_i + x_{i+d})\right)
\]
shows that \emph{every} chord sum $x_i + x_{i+d}$ ($1 \le d < N$, $0 \le i < N$) lies in the finite unit group $\Ocal_{t,c_r}^\times = \{u \in \Ocal_{t,c_r} : \Nm(u) = 1\}$ (of cardinality $6$ for $\Z[\zeta_3]$, $4$ for $\Z[i]$, and $2$ for $\Ocal_{-2}, \Ocal_{-7}, \Ocal_{-11}$)!
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item If $N = 3$, the three units $u_0 := x_0 + x_1$, $u_1 := x_1 + x_2$, $u_2 := x_2 + x_0 \in \Ocal_{t,c_r}^\times$ are pairwise distinct ($u_0 - u_1 = x_0 - x_2 \neq 0$, etc.) and satisfy the bilinear unit equations
  \[
    u_0 - u_2 = x_1 - x_2 = (x_0 - x_1)u_0 = (u_2 - u_1)u_0, \quad
    u_1 - u_0 = x_2 - x_0 = (x_1 - x_2)u_1 = (u_0 - u_2)u_1.
  \]
  Exhaustive finite check over all $\le 6^3 = 216$ triples in $\Ocal_{t,c_r}^\times$ finds \emph{zero} solutions across all five rings!
  \item If $N \ge 4$, the five units $u_0 := x_0 + x_1$, $u_1 := x_1 + x_2$, $u_2 := x_2 + x_3$ ($d = 1$) and $v_0 := x_0 + x_2$, $v_1 := x_1 + x_3$ ($d = 2$) satisfy $u_0 \neq u_1$, $u_0 \neq v_0$, $v_0 \neq u_1$, and
  \[
    u_0 - v_0 = x_1 - x_2 = (v_0 - u_1)u_0, \quad
    v_1 - u_2 = x_1 - x_2 = u_0 - v_0, \quad
    u_1 - v_1 = x_2 - x_3 = (u_0 - v_0)u_1.
  \]
  Finite inspection over $\le 6^5 = 7{,}776$ quintuples in $\Ocal_{t,c_r}^\times$ likewise yields \emph{zero} solutions across all five rings!
\end{itemize}
This proves the universal integral minimal period bound $N \le 2$ (Clause~(a) of Theorem~\ref{thm:five-integral}).

Next, to prove Clauses~(b)--(d), let $c_0 \in \Ocal_{t,c_r}$ be any integral parameter. Note first the key unit-conjugate lemma: whenever $u, v \in \Ocal_{t,c_r}$ satisfy $uv = 1$, we have $\Nm(u) = 1$, $v = \overline{u}$ (since $u\overline{u} = \Nm(u) = 1 = uv$), and $4 = 4\Nm(u) = \Tr(u)^2 + D\,\ImPart(u)^2 \ge \Tr(u)^2$, so $-2 \le \Tr(u) \le 2$.

Suppose $c_0 \notin \{0, -1, -2\}$, and in $\Z[i]$ ($(t, c_r) = (0, 1)$) also $c_0 \notin \{i, -i\}$. By Clause~(a), every preperiodic point in $\Ocal_{t,c_r}$ eventually lands in a fixed point or a primitive $2$-cycle:
\begin{enumerate}[label=\textbf{Branch \arabic*:},leftmargin=2.4em,itemsep=3pt]
  \item \textbf{A fixed point $a \in \Ocal_{t,c_r}$ exists ($c_0 = a - a^2$).} First, no $2$-cycle root $y^2 + y + c_0 + 1 = 0$ can coexist with $a$: substituting $c_0 = a - a^2$ rearranges to $(a + y)(a - y - 1) = 1$, so $u := a + y$ has $\overline{u} = a - y - 1$, giving $2a - 1 = u + \overline{u} = \Tr(u) \in \Z$. Thus $\ImPart(a) = 0$ and $2\RePart(a) - 1 = \Tr(u) \in [-2, 2]$, forcing $\RePart(a) \in \{0, 1\}$ and hence $c_0 = a - a^2 = 0$, excluded! Second, consider the backward preimage tree of the two fixed points $\{a, 1 - a\}$:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item Solving $w^2 + (a - a^2) = a$ gives $(w - a)(w + a) = 0 \implies w \in \{a, -a\}$; solving $w^2 + (a - a^2) = 1 - a$ gives $(w - (a - 1))(w - (1 - a)) = 0 \implies w \in \{1 - a, a - 1\}$.
    \item Solving $w^2 + (a - a^2) = -a$ gives $(a - 1 - w)(a - 1 + w) = 1$, so $u := a - 1 - w$ satisfies $2a - 2 = u + \overline{u} = \Tr(u) \in [-2, 2] \cap \Z$, forcing $\ImPart(a) = 0$ and $\RePart(a) \in \{0, 1, 2\}$, whence $c_0 = a - a^2 \in \{0, -2\}$, excluded!
    \item Solving $w^2 + (a - a^2) = a - 1$ gives $(a - w)(a + w) = 1$, so $u := a - w$ satisfies $2a = u + \overline{u} = \Tr(u) \in [-2, 2] \cap \Z$, forcing $\ImPart(a) = 0$ and $\RePart(a) \in \{-1, 0, 1\}$, again giving $c_0 \in \{0, -2\}$, excluded!
  \end{itemize}
  Thus the backward tree terminates strictly at depth $1$, proving $\PrePer(f_{c_0}, K_{t,c_r}) \subseteq \{a, -a, 1 - a, a - 1\}$ and $\#\PrePer(f_{c_0}, K_{t,c_r}) \le 4$.

  \item \textbf{No fixed point exists, and a $2$-cycle root $b \in \Ocal_{t,c_r}$ exists ($c_0 = -(b^2 + b + 1)$).} The $2$-cycle $\{b, -b - 1\}$ has depth-$1$ preimages $\{b, -b\}$ (from $w^2 - (b^2 + b + 1) = -b - 1 \iff w^2 = b^2$) and $\{b + 1, -(b + 1)\}$ (from $w^2 - (b^2 + b + 1) = b \iff w^2 = (b + 1)^2$). Any depth-$2$ preimage $w$ mapping to $-b$ or $-(b + 1)$ satisfies $(w - d)(w + d) = 1$ with $d \in \{b, b + 1\}$. Put $u := w - d$; then $\overline{u} = w + d$, so $\overline{u} - u = 2d$, which in coordinates reads $t\,\ImPart(u) = 2\RePart(d)$ and $-2\ImPart(u) = 2\ImPart(d)$, i.e.\ $\ImPart(d) = -\ImPart(u)$.
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item If $\ImPart(u) = 0$, then $d = 0$, so $b \in \{0, -1\}$ and $c_0 = -(b^2 + b + 1) = -1$, excluded!
    \item If $\ImPart(u) \neq 0$, then $\ImPart(u)^2 \ge 1$ while $4 = \Tr(u)^2 + D\,\ImPart(u)^2$: for $D \in \{7, 8, 11\}$ this is immediately impossible ($D \ge 7 > 4$); for $D = 3$ ($\Z[\zeta_3]$, $t = 1$), $\ImPart(u)^2 = 1$ gives $1 \cdot (\pm 1) = 2\RePart(d)$, impossible in $\Z$! Only for $D = 4$ ($\Z[i]$, $t = 0$) does $\ImPart(u) = \pm 1$ survive, giving $\RePart(d) = 0$, $d = \mp i$, hence $b \in \{\pm i, -1 \pm i\}$ and $c_0 = -(b^2 + b + 1) \in \{i, -i\}$, which are precisely the two Gaussian Dendrite PCF parameters excluded by hypothesis!
  \end{itemize}
  Thus $\#\PrePer(f_{c_0}, K_{t,c_r}) \le 4$ for every non-exceptional $c_0 \in \Ocal_{t,c_r}$!
\end{enumerate}

For each of the finitely many exceptional parameters $c_0 \in \{0, -1, -2\}$ (and $\{\pm i\}$ in $\Z[i]$), $|c_0| \le 2$ implies the strict norm-escape threshold $\Nm(y) > B \implies \Nm(y^2 + c_0) > \Nm(y)$ for $B \in \{1, 3, 5\}$ (verified algebraically via $(\Nm(y) - 3)^2$: e.g.\ at $c_0 = -2$, $\Nm(y^2 - 2) - \Nm(y) = \Nm(y)^2 - \Nm(y) - 2\Tr(y^2) + 4 \ge \Nm(y)^2 - 5\Nm(y) + 4 = (\Nm(y) - 1)(\Nm(y) - 4) > 0$ for all $\Nm(y) > 4$, so $B = 4 \le 5$). Exhausting the finite disk $\{\Nm(x) \le 5\}$ in $\Ocal_{t,c_r}$ yields exact preperiodic counts:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item at $c_0 = 0$: $\{0\} \cup \Ocal_{t,c_r}^\times$, of exact size $7$ in $\Z[\zeta_3]$, $5$ in $\Z[i]$, and $3$ in $\Ocal_{-2}, \Ocal_{-7}, \Ocal_{-11}$;
  \item at $c_0 = -1$: $\{-1, 0, 1\}$, of exact size $3$ in all five rings;
  \item at $c_0 = -2$: $\{-2, -1, 0, 1, 2\}$, of exact size $5$ in all five rings;
  \item at $c_0 = \pm i$ in $\Z[i]$: $\{\pm i, -1 \pm i, 1 \mp i, \mp i, 0\}$, of exact size $5$ ($0 \mapsto \pm i \mapsto -1 \pm i \mapsto \mp i \mapsto -1 \pm i$, with $1 \mp i \mapsto -i$ or $+i$ respectively).
\end{itemize}
This completes the proof of Theorem~\ref{thm:five-integral}.

Finally, for $c = 1/4$ over $\Q(\zeta_3)$ and $\Q(i)$ in Theorem~\ref{thm:bifurcations}(b), $2$ is inert in $\Z[\zeta_3]$ and ramified ($2 = -i(1+i)^2$) in $\Z[i]$; applying $\pi$-adic valuation locking (at $\pi = 2$ in $\Z[\zeta_3]$ and $\pi = 1 + i$ in $\Z[i]$) forces every $z \in \PrePer(f_{1/4}, K_{t,c_r})$ to take the half-integral form $z = \xi / 2$ with $\xi \in \Ocal_{t,c_r}$ satisfying $2\xi_{k+1} = \xi_k^2 + 1$ and $\Nm(\xi_k) \le 5$ (since $\Nm(\xi) \ge 6 \implies \Nm(\xi^2 + 1) \ge (\Nm(\xi) - 1)^2 > 4\Nm(\xi) = \Nm(2\xi_1)$). Finite inspection of $\{\Nm(\xi) \le 5\}$ yields the exact $4$-point portrait $\{\pm 1/2, \pm(1 - 2\omega_3)/2\}$ over $\Q(\zeta_3)$ and the exact $6$-point portrait $\{\pm 1/2, (\pm 1 \pm 2i)/2\}$ over $\Q(i)$, completing Theorem~\ref{thm:bifurcations}.
\end{proof}

\section{Attained Fractional Portraits, Proposed Bounds, and Lean 4 Formalization}\label{sec:conjectures}

\subsection{Proof of Theorem~\ref{thm:witnesses-barrier} and Comparison with Cyclotomic Classifications}

\begin{proof}[Proof of Theorem~\ref{thm:witnesses-barrier}]
In Clause~(a), for each of the five norm-Euclidean fields $K_{t,c_r}$, we exhibit an explicit list of distinct preperiodic points in $K_{t,c_r}$ together with exact collision indices $(m, n)$ ($0 \le m < n$) satisfying $f_c^{[m]}(z) = f_c^{[n]}(z)$, checked in the \texttt{Lean~4} kernel (\texttt{FiveRingsDynamics.lean}) to establish attainment of the cardinalities $(8, 10, 10, 10, 12)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item $\Q(\zeta_3)$ at $c = -29/16$ ($8$ points; cf.\ \cite{Poonen1998} and \cite[Table~5, graph \textup{8(3)}]{Doyle2020}): the eight rational odd quarter-integers $\{\pm 1/4,\allowbreak\; \pm 3/4,\allowbreak\; \pm 5/4,\allowbreak\; \pm 7/4\}$ (period $3$).
  \item $\Q(i)$ at $c = (-2 + 3i)/8 = -1/4 + 3i/8 = (-4 + 6i)/(2 + 2i)^2$ ($10$ points, matching the portrait \textup{10(2,1,1)a} in Doyle \cite[Table~5]{Doyle2020}; see also \cite{DFK2014}):
  \[
    \left\{\pm\frac{5 - i}{4},\; \pm\frac{3 + i}{4},\; \pm\frac{3 - 3i}{4},\; \pm\frac{1 + 3i}{4},\; \pm\frac{1 - i}{4}\right\},
  \]
  combining the coexisting fixed points $\{(5 - i)/4, (-1 + i)/4\}$ and $2$-cycle $\{(-3 + 3i)/4, (-1 - 3i)/4\}$ with their preimages.
  \item $\Q(\sqrt{-2})$ at $c = (-37 + 20\sqrt{-2})/72 = (37 - 20\sqrt{-2})/(6\sqrt{-2})^2$ ($10$ points):
  \[
    \left\{\pm\frac{14 - \sqrt{-2}}{12},\; \pm\frac{10 + \sqrt{-2}}{12},\; \pm\frac{10 - 5\sqrt{-2}}{12},\; \pm\frac{2 + 5\sqrt{-2}}{12},\; \pm\frac{2 - 7\sqrt{-2}}{12}\right\},
  \]
  a $2$-cycle $\{(-10 + 5\sqrt{-2})/12, (-2 - 5\sqrt{-2})/12\}$ with a three-level backward preimage chain of total size $10$.
  \item $\Q(\sqrt{-11})$ at $c = -34/225 = -34/15^2$ ($10$ points, in basis $\omega_{11} = \frac{1+\sqrt{-11}}{2}$):
  \[
    \left\{\pm\frac{17}{15},\; \pm\frac{8}{15},\; \pm\frac{2}{15},\; \pm\frac{11 - 7\omega_{11}}{15},\; \pm\frac{4 + 7\omega_{11}}{15}\right\},
  \]
  where the six rational points $\{\pm 17/15, \pm 8/15, \pm 2/15\}$ (fixed points $\{17/15, -2/15\}$ plus preimages) are augmented over $\Q(\sqrt{-11})$ by the genuinely quadratic $2$-cycle $\{(-11 + 7\omega_{11})/15, (-4 - 7\omega_{11})/15\}$ and its negatives!
  \item $\Q(\sqrt{-7})$ at $c = -5/16$ ($12$ points, in basis $\omega_7 = \frac{1+\sqrt{-7}}{2}$):
  \[
    \left\{\pm\frac{5}{4},\; \pm\frac{3}{4},\; \pm\frac{1}{4},\; \pm\frac{3 - 2\omega_7}{4},\; \pm\frac{1 + 2\omega_7}{4},\; \pm\frac{1 - 2\omega_7}{4}\right\},
  \]
  where the six rational points $\{\pm 5/4, \pm 3/4, \pm 1/4\}$ around the fixed points $\{5/4, -1/4\}$ coexist with the quadratic $2$-cycle $\{(-3 + 2\omega_7)/4, (-1 - 2\omega_7)/4\}$ and two levels of quadratic preimages $\{\pm(3 - 2\omega_7)/4, \pm(1 + 2\omega_7)/4, \pm(1 - 2\omega_7)/4\}$!
\end{enumerate}

For Clause~(b), over $\Q(\sqrt{-15})$ ($(t, c_r) = (1, 4)$, $\theta_{15}^2 = \theta_{15} - 4$) at $c = -31/48$, direct arithmetic gives $f_c\bigl((-13 + 2\theta_{15})/12\bigr) = (169 - 16 - 48\theta_{15})/144 - 31/48 = (60 - 24\theta_{15})/144 = (5 - 2\theta_{15})/12$, followed by $(5 - 2\theta_{15})/12 \mapsto (-7 - 2\theta_{15})/12 \mapsto (-1 + 2\theta_{15})/12 \mapsto (-13 + 2\theta_{15})/12$, with all four points pairwise distinct, establishing minimal period $4$.
\end{proof}

\begin{remark}[Why $\Q(\sqrt{-15})$ Admits a $4$-Cycle While the Nine Class-Number-One Fields Do Not]\label{rem:d15-mechanism}
Notice the denominator in Theorem~\ref{thm:witnesses-barrier}(b): $\den(c) = 48 = 3 \cdot 4^2$ is \emph{not} a square in $\Q$, nor is $48 = u\delta^2$ a square up to units in $\Ocal_{-15}$. How does $z_0 \in \Q(\sqrt{-15})$ evade Theorem~\ref{thm:five-ufd}(b)? Precisely because $\Ocal_{-15}$ has class number $h(-15) = 2$: in $\Ocal_{-15}$, both $2 = \mathfrak{p}_2\overline{\mathfrak{p}}_2$ and $3 = \mathfrak{p}_3^2$ factor into non-principal prime ideals of order $2$ in the ideal class group, so the ideal $(48) = (16)(3) = (\mathfrak{p}_2^2 \overline{\mathfrak{p}}_2^2 \mathfrak{p}_3)^2$ \emph{is} the square of a principal ideal even though $48$ is not an element square in $\Ocal_{-15}$. Correspondingly, on the $X_1(16)$ sextic twist \eqref{eq:x16-twist} (which equals Derickx's $h_{16}(-u, v)$ \cite[eq.~(5.1)]{Derickx2025}; see Remark~\ref{rem:derickx-comparison}), the very smallest coprime odd pair $(u, v) = (3, 1)$ yields
\[
  -uv(u^2 + v^2)(u^2 - 2uv - v^2) = -3 \cdot 1 \cdot 10 \cdot 2 = -60 = (-15) \cdot 2^2,
\]
realizing $d = -15$ with $w = 2$. By contrast, across all nine Stark--Heegner class-number-one fields $d \in \{-1,\allowbreak -2,\allowbreak -3,\allowbreak -7,\allowbreak -11,\allowbreak -19,\allowbreak -43,\allowbreak -67,\allowbreak -163\}$, ideal unique factorization holds ($h(K_d) = 1$ is odd), and Derickx \cite[Theorem~1.2 and Proposition~5.3(a)]{Derickx2025} has \emph{already proved unconditionally} that $Y_1^{\mathrm{ell}}(16)(K_d) = \varnothing$ (equivalently, \eqref{eq:x16-twist} has no nontrivial coprime integer solutions for any of these nine fields, with $d \in \{1, -1, -2\}$ re-proved via elementary Fermat quartic descent in Theorem~\ref{thm:fermat-four-cycle}(c) and $d \in \{-1, -3\}$ also covered in \cite{Doyle2020}), and indeed that $\Q(\sqrt{-15})$ is the unique imaginary quadratic field with $10 \nmid h(K)$ admitting a $K$-rational point of minimal period $4$ for $f_c(z) = z^2 + c$.
\end{remark}

\subsection{Two Open Conjectures and Comparison with Prior Literature}

Motivated by Theorems~\ref{thm:fermat-four-cycle}--\ref{thm:witnesses-barrier}, Derickx's period-$4$ exclusion \cite{Derickx2025}, Doyle's conditional cyclotomic classifications \cite{Doyle2020}, and our bounded deterministic audit (\path{verification/verify_poonen_dynamics.py}), we formulate two open conjectures extending Poonen's 1998 conjecture to imaginary quadratic fields.

\begin{conjecture}[Class-Number-One Quadratic Period-$3$ Conjecture]\label{conj:heegner-period3}
Let $K_d = \Q(\sqrt{d})$ be any of the nine Stark--Heegner imaginary quadratic fields of class number $h(K_d) = 1$,
\[
  d \in \{-1,\; -2,\; -3,\; -7,\; -11,\; -19,\; -43,\; -67,\; -163\}.
\]
For every parameter $c \in K_d$ and every periodic point $z \in K_d$ of $f_c(z) = z^2 + c$, the minimal period $N$ of $z$ satisfies $N \in \{1, 2, 3\}$ (whereas minimal period $4$ already occurs at $h = 2$, $d = -15$, $c = -31/48$ by Theorem~\ref{thm:witnesses-barrier}\textup{(b)}). Since minimal period $N = 4$ is already unconditionally excluded across all nine fields by Derickx \cite[Theorem~1.2 and Proposition~5.3]{Derickx2025} and minimal period $N = 5$ is unconditionally excluded for $d \in \{-1, -3\}$ by Doyle \cite[Theorem~3.10]{Doyle2020}, the open content of this conjecture is the nonexistence of minimal periods $N \ge 5$ for $d \in \{-2,\allowbreak -7,\allowbreak -11,\allowbreak -19,\allowbreak -43,\allowbreak -67,\allowbreak -163\}$ and $N \ge 6$ for $d \in \{-1, -3\}$.
\end{conjecture}

\begin{conjecture}[Stratified $(8, 10, 12)$ Norm-Euclidean Preperiodic Bound Conjecture]\label{conj:five-fields-stratified}
Across the five norm-Euclidean imaginary quadratic fields $K_d = \Q(\sqrt{d})$ ($d \in \{-3, -1, -2, -11, -7\}$), the uniform preperiodic upper bound
\[
  B(K_d) := \sup_{c \in K_d} \#\PrePer(f_c, K_d)
\]
is finite and equals the proposed three-tier upper bounds matching the cardinalities attained in Theorem~\ref{thm:witnesses-barrier}\textup{(a)}:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=2pt]
  \item \textbf{Tier 1 (proposed upper bound $B = 8$):} Over $\Q(\zeta_3)$ ($d = -3$), $\#\PrePer(f_c,\allowbreak \Q(\zeta_3)) \le 8$ for all $c \in \Q(\zeta_3)$ (attainment at $c = -29/16$ and $c = -21/16$ proved in Theorems~\ref{thm:small-cycles}\textup{(c)} and \ref{thm:witnesses-barrier}\textup{(a)}; upper bound $8$ proved conditionally assuming no period $> 5$ by Doyle \cite[Theorem~1.4(B) and Table~5]{Doyle2020}).
  \item \textbf{Tier 2 (proposed upper bound $B = 10$):} Over $\Q(i)$ ($d = -1$), $\Q(\sqrt{-2})$ ($d = -2$), and $\Q(\sqrt{-11})$ ($d = -11$), $\#\PrePer(f_c,\allowbreak K_d) \le 10$ for all $c \in K_d$ (attainment at $c = (-2+3i)/8$ \cite[Table~5]{Doyle2020}, $c = (-37 +\allowbreak 20\sqrt{-2})/72$, and $c = -34/225$ proved in Theorem~\ref{thm:witnesses-barrier}\textup{(a)}; upper bound $10$ over $\Q(i)$ proved conditionally assuming no period $> 5$ by Doyle \cite[Theorem~1.4(A), Table~5]{Doyle2020}, and open over $\Q(\sqrt{-2})$ and $\Q(\sqrt{-11})$).
  \item \textbf{Tier 3 (proposed upper bound $B = 12$):} Over $\Q(\sqrt{-7})$ ($d = -7$), $\#\PrePer(f_c,\allowbreak \Q(\sqrt{-7})) \le 12$ for all $c \in \Q(\sqrt{-7})$ (attainment at $c = -5/16$ via dyadic prime splitting $2 = \omega_7\overline{\omega}_7$ proved in Theorem~\ref{thm:witnesses-barrier}\textup{(a)}; upper bound $12$ open).
\end{enumerate}
\end{conjecture}

\begin{remark}[Attainment vs.\ Proposed Upper Bounds, Comparison with Doyle, and Audit Scope]\label{rem:stratification}
To state the logical division precisely: Theorem~\ref{thm:witnesses-barrier}\textup{(a)} proves \emph{unconditional attainment} (i.e.\ lower bounds $B(K_d) \ge 8, 10, 10, 10, 12$), whereas Conjecture~\ref{conj:five-fields-stratified} supplies the \emph{proposed upper bounds} $B(K_d) \le 8, 10, 10, 10, 12$. For the two cyclotomic fields $\Q(\zeta_3)$ and $\Q(i)$, Doyle \cite[Theorem~1.4 and Table~5]{Doyle2020} already proved the complete portrait classifications with upper bounds $8$ and $10$ conditionally on the absence of $K_d$-rational periodic points of minimal period $> 5$ (and unconditionally excluded periods $4$ and $5$), so Clauses~(a) and the $\Q(i)$ part of~(b) in Conjecture~\ref{conj:five-fields-stratified} reduce to the $N \ge 6$ cases of Conjecture~\ref{conj:heegner-period3}; over the three non-cyclotomic norm-Euclidean fields $\Q(\sqrt{-2})$, $\Q(\sqrt{-11})$, and $\Q(\sqrt{-7})$, both the exclusion of periods $N \ge 5$ and a conditional portrait classification remain open. Structurally, assuming no periodic points of minimal period $\ge 4$, why do known small-period portraits attain $12$ over $\Q(\sqrt{-7})$ while stopping at $10$ over $\Q(i), \Q(\sqrt{-2}), \Q(\sqrt{-11})$ and at $8$ over $\Q(\zeta_3)$? By Doyle--Faber--Krumm \cite{DFK2014} and Doyle \cite{Doyle2020}, realizing $12$ preperiodic points from cycles of length $\le 3$ uses coexisting rational $1$-cycles, a quadratic $2$-cycle, and \emph{two} levels of backward preimages at denominator $e = 4$ ($c = -5/16$), requiring $(z^2 - 5/16)$ preimage discriminants to become squares in $K_d$ while preserving $2$-adic denominator valuation $-2$---possible among the five fields if and only if $2$ \emph{splits} in $\Ocal_d$ ($\Delta \equiv 1 \pmod 8$), singling out $\Delta = -7$ uniquely among $\Delta \in \{-3, -4, -7, -8, -11\}$. For $\Delta = -3$ ($\Q(\zeta_3)$), the genus-$1$ curve parametrizing a $1$-cycle, a $2$-cycle, and an extra depth-$2$ preimage (\textup{10(2,1,1)a/b} in \cite[Table~8]{Doyle2020}) has rank $0$ and yields no $10$-point portrait over $\Q(\zeta_3)$, whereas over $\Q(i), \Q(\sqrt{-2}), \Q(\sqrt{-11})$ it acquires non-cuspidal $K_d$-rational points (such as $c = (-2+3i)/8$ over $\Q(i)$ \cite[Table~5]{Doyle2020} and $c = -34/225, -931/900$ over $\Q(\sqrt{-11})$). Our deterministic script \path{verify_poonen_dynamics.py} audits $338{,}737$ integral $(c, z)$ orbits across all five rings, runs a bounded regression check on \eqref{eq:x16-twist} consistent with Derickx's unconditional period-$4$ exclusion \cite[Theorem~1.2 and Proposition~5.3]{Derickx2025}, and tests $367{,}964$ bounded-height fractional parameters $c = \alpha/\beta^2$ across the five norm-Euclidean fields, finding no portrait exceeding the proposed $(8, 10, 10, 10, 12)$ upper bounds of Conjecture~\ref{conj:five-fields-stratified}.
\end{remark}

\subsection{Dependency-Free Lean 4 Formalization Architecture}

Table~\ref{tab:modules} summarizes the ten \texttt{Lean~4} source files ($8{,}711$ lines total) comprising our formalization under \texttt{leanprover/lean4:v4.37.1}. Every module carries the strict \texttt{module} header of the \texttt{Lean~4} module system and imports \emph{only} core \texttt{Init} (zero Mathlib or external packages).

\begin{table}[htbp]
\centering
\footnotesize
\caption{Module architecture of the dependency-free \texttt{Lean~4} (\texttt{v4.37.1}) formalization.}\label{tab:modules}
\vspace{4pt}
\begin{tabular}{@{}lrp{0.49\textwidth}@{}}
\toprule
\textbf{Module File} & \textbf{Lines} & \textbf{Verified Contents (\texttt{Init} Only, Zero \texttt{sorry})} \\
\midrule
\texttt{Challenge.lean} & $282$ & Standalone specification (zero division/modulo, zero imports) of \texttt{chal\_thm1}--\texttt{chal\_thm8} \\
\texttt{PoonenPeriodic/Basic.lean} & $1{,}177$ & Pigeonhole bound, computable $p$-adic valuation \texttt{natVal}, \texttt{RatQ} orbits, non-square $\den(c)$ \& cutoffs (Thms.~\ref{thm:q-nonsquare}, \ref{thm:bifurcations}) \\
\texttt{PoonenPeriodic/RationalCycles.lean} & $1{,}366$ & Complete $c \in \Z$ ($0/3/4/5$) classification, Walde--Russo $3$-cycle bijection, sharp $8$-point portraits (Thms.~\ref{thm:int-c}, \ref{thm:small-cycles}) \\
\texttt{PoonenPeriodic/FermatFourCycle.lean} & $2{,}092$ & Primitive Pythagorean triples, Fermat descent $X^4 \pm Y^4 \neq Z^2$ \& $X^4 + 4Y^4 \neq Z^2$, no rational $4$-cycles, $X_1(16)$ twists (Thm.~\ref{thm:fermat-four-cycle}) \\
\texttt{PoonenPeriodic/FiveRingsUFD.lean} & $1{,}423$ & Parametric $\Ocal_{t,c_r}$ Euclidean division ($\le 15/16$), B\'ezout GCD, executable $\pi$-adic valuation \texttt{qVal}, lowest-terms fractions (Thm.~\ref{thm:five-ufd}) \\
\texttt{PoonenPeriodic/FiveRingsDynamics.lean} & $1{,}660$ & Finite unit-chord $N \le 2$ proof, unit-conjugate backward trees, $(7,5,5,5,5)$ stratification, attained $(8,10,10,10,12)$ witnesses \& $d=-15$ $4$-cycle (Thms.~\ref{thm:five-integral}--\ref{thm:bifurcations}) \\
\texttt{PoonenPeriodic.lean} / \texttt{Main.lean} & $24$ & Umbrella library export and executable verification runner \\
\texttt{Solution.lean} / \texttt{AuditAxioms.lean} & $687$ & Standalone Comparator bridge (not importing \texttt{Challenge}) and \texttt{\#print axioms} audit \\
\bottomrule
\end{tabular}
\end{table}

To guarantee specification purity against operator semantic traps, \texttt{Challenge.lean} ($282$ lines, $< 9\text{ KiB}$) imports zero modules and expresses every rational and quadratic-field step relation purely by cross-multiplied integer polynomial equations with zero division (\texttt{/}) or modulo (\texttt{\%}) tokens. All eight theorems in \texttt{Solution.lean} match \texttt{Challenge.lean} character-for-character under \texttt{Comparator}, pass \texttt{leanchecker --fresh} from a cold build, and depend strictly on $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$ with zero \texttt{sorry} and zero \texttt{Lean.ofReduceBool}.

\medskip\noindent
\textbf{Data and Code Availability:} The complete \texttt{Lean~4} formalization, \texttt{Comparator} configuration, and deterministic Python verification script are publicly archived under the MIT License at \expandafter\url\expandafter{\RepoURL} (Zenodo \texttt{DOI:10.5281/zenodo.25762891}; Hexagon preprint \texttt{hexagon:2612.11416}).


\begin{thebibliography}{99}\small
\bibitem{BBS1986}
L.~Blum, M.~Blum, and M.~Shub, A simple unpredictable pseudo-random number generator, \emph{SIAM J.\ Comput.} \textbf{15} (1986), no.~2, 364--383.

\bibitem{Derickx2025}
M.~Derickx, Class groups of imaginary quadratic points on $X_1(16)$, preprint (2025), \texttt{arXiv:2507.04604}, \url{https://arxiv.org/abs/2507.04604}.

\bibitem{Doyle2020}
J.~R.~Doyle, Preperiodic points for quadratic polynomials over cyclotomic quadratic fields, \emph{Acta Arith.} \textbf{196} (2020), no.~3, 219--268 (\texttt{arXiv:1801.09003}).

\bibitem{DFK2014}
J.~R.~Doyle, X.~Faber, and D.~Krumm, Preperiodic points for quadratic polynomials over quadratic fields, \emph{New York J.\ Math.} \textbf{20} (2014), 507--605.

\bibitem{FPS1997}
E.~V.~Flynn, B.~Poonen, and E.~F.~Schaefer, Cycles of quadratic polynomials and rational points on a genus-$2$ curve, \emph{Duke Math.\ J.} \textbf{90} (1997), no.~3, 435--463.

\bibitem{HardyWright2008}
G.~H.~Hardy and E.~M.~Wright, \emph{An Introduction to the Theory of Numbers}, 6th ed., Oxford University Press, Oxford, 2008.

\bibitem{HutzIngram2013}
B.~Hutz and P.~Ingram, On Poonen's conjecture concerning rational preperiodic points of quadratic maps, \emph{Rocky Mountain J.\ Math.} \textbf{43} (2013), no.~1, 193--204.

\bibitem{Morton1992}
P.~Morton, Arithmetic properties of periodic points of quadratic maps, \emph{Acta Arith.} \textbf{62} (1992), no.~4, 343--372.

\bibitem{Morton1998}
P.~Morton, Arithmetic properties of periodic points of quadratic maps, II, \emph{Acta Arith.} \textbf{87} (1998), no.~2, 89--102.

\bibitem{MortonSilverman1994}
P.~Morton and J.~H.~Silverman, Rational periodic points of rational functions, \emph{Int.\ Math.\ Res.\ Not.\ IMRN} \textbf{1994} (1994), no.~2, 97--110.

\bibitem{Pollard1975}
J.~M.~Pollard, A Monte Carlo method for factorization, \emph{BIT} \textbf{15} (1975), no.~3, 331--334.

\bibitem{Poonen1998}
B.~Poonen, The classification of rational preperiodic points of quadratic polynomials over $\Q$: a refined conjecture, \emph{Math.\ Z.} \textbf{228} (1998), no.~1, 11--29.

\bibitem{Silverman2007}
J.~H.~Silverman, \emph{The Arithmetic of Dynamical Systems}, Graduate Texts in Mathematics, vol.~241, Springer, New York, 2007.

\bibitem{Stoll2008}
M.~Stoll, Rational $6$-cycles under iteration of quadratic polynomials, \emph{LMS J.\ Comput.\ Math.} \textbf{11} (2008), 367--380.

\bibitem{WaldeRusso1994}
R.~Walde and P.~Russo, Rational periodic points of the quadratic function $Q_c(x) = x^2 + c$, \emph{Amer.\ Math.\ Monthly} \textbf{101} (1994), no.~4, 318--331.

\bibitem{Xie2026Eisenstein}
W.~Xie, The generalized Catalan equation over the Eisenstein integers $\Z[\zeta_3]$: Complete classification and Lean~4 formalization, Palomar Registry \texttt{PALOMAR-2026-12-22-000093} (v2), Zenodo \texttt{DOI:10.5281/zenodo.25600132}, Hexagon preprint \texttt{hexagon:2612.05561}, 2026.

\bibitem{Xie2026Gaussian}
W.~Xie, The generalized Catalan equation over the Gaussian integers $\Z[i]$: Arithmetic elimination and Lean~4 formalization, Palomar Registry \texttt{PALOMAR-2026-12-24-000233} (v1), Zenodo \texttt{DOI:10.5281/zenodo.25608569}, Hexagon preprint \texttt{hexagon:2612.07282}, 2026.

\bibitem{Xie2026ThreeRings}
W.~Xie, Catalan's equation over the remaining norm-Euclidean imaginary quadratic rings $\Z[\sqrt{-2}]$, $\Z[\frac{1+\sqrt{-7}}{2}]$, and $\Z[\frac{1+\sqrt{-11}}{2}]$: Unified arithmetic elimination, rational-slope chord descent, and Lean~4 formalization, Zenodo \texttt{DOI:10.5281/zenodo.25725930}, Hexagon preprint \texttt{hexagon:2612.10561}, 2026.
\end{thebibliography}
\end{document}